\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{diffink}{HTML}{1F5AA6}
\definecolor{difffill}{HTML}{DCEAF7}
\definecolor{mesoink}{HTML}{B8560C}
\definecolor{mesofill}{HTML}{FDECE0}
\definecolor{accentver}{HTML}{C02828}
\definecolor{midgray}{HTML}{6E757C}

\newcommand{\papertitle}{Poisson--Dirichlet Exchange Cycles in the\\[0.14em]
  Dilute Three-Dimensional Bose--Hubbard Gas}
\newcommand{\pdfpapertitle}{Poisson-Dirichlet Exchange Cycles in the Dilute Three-Dimensional Bose-Hubbard Gas}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 28, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Poisson-Dirichlet exchange cycles, total variation convergence to the ideal gas, and canonical permutation laws in the dilute three-dimensional Bose-Hubbard gas},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.32\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}
\AddToHook{cmd/subsection/before}{\par\Needspace{7\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{permthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{permrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{permthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{permrem}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.44\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.05}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.34\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ee}{\mathrm e}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\E}{\mathbb E}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\dtv}{d_{\mathrm{TV}}}
\newcommand{\PD}{\mathrm{PD}}

\newcommand{\ind}{\mathbf{1}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\begin{center}
{\fontsize{13.4}{16.8}\selectfont\bfseries \papertitle\par}
\vspace{0.55\baselineskip}
{\normalsize \paperauthor\par}
\vspace{0.12\baselineskip}
{\footnotesize\color{subgray} \affiliation\par}
\vspace{0.12\baselineskip}
{\footnotesize\color{subgray} \draftdate\par}
\end{center}

\begin{abstract}
In Feynman's path-integral picture of Bose--Einstein condensation, normalizing the
permutation weights in the canonical partition function defines a probability law
\(p_g\) on particle permutations \(\pi \in S_N\). While the relative lengths of
macroscopic exchange cycles in the condensed ideal Bose gas follow the universal
Poisson--Dirichlet law \(\PD(1)\), repulsive on-site interactions couple worldlines
through equal-time contacts and obstruct cycle factorization. Here we determine the
asymptotic exchange-cycle statistics of the dilute three-dimensional soft-core
Bose--Hubbard model with on-site repulsion \(g \ge 0\) on a periodic cubic torus of
side \(\ell\) across two complementary regimes, including zero temperature taken first
at fixed volume. At and beyond the box diffusion time, when the inverse temperature
\(\beta\) keeps \(\beta/\ell^2\) bounded below by a positive constant while \(g\),
\(gN/\ell\), and the density \(\rho = N/\ell^3 \le 2\) remain bounded as
\(\ell, N \to \infty\), interactions wash out across the entire symmetric group:
\(p_g\) converges in total variation to the ideal Bose gas \(p_0\) at the exact same
volume, particle number, and temperature. Whenever \(\beta/\ell^2 \to b \in (0,\infty]\),
this exposes a sharp scale separation: the ranked normalized cycle lengths converge in
distribution in \(\ell^1\) to \(\PD(1)\), asymptotically independently of the counts of
cycles of any fixed finite set of lengths, yet for every finite \(b > 0\) nonzero
momentum modes modify the limiting short-cycle counts and the total variation distance
from the uniform permutation \(U_N\) converges to a strictly intermediate limit
\(D_b \in (0, 1)\). Strikingly, the Poisson--Dirichlet limit persists even strictly
below the box diffusion scale, including sequences with \(\beta/\ell^2 \to 0\). In a
complementary dilute regime where the healing length \(h = (g\rho)^{-1/2}\) diverges
with \(\log \ell = o(\rho h^3)\) and temperature \(0 \le T = O(g\rho)\) at bounded
\(g > 0\) and \(0 < \rho \le 2\), an auxiliary random selection of worldline segments
grouped by starting position on the healing-length scale and a determinantal hitting
estimate driven by three-dimensional effective resistance force the first-return
induced permutation on any fixed \(k\) distinct particles to become uniform, driving
the ranked normalized cycle lengths to \(\PD(1)\) in distribution in \(\ell^1\)
whenever \(N \to \infty\). All main theorems are formally verified in Lean~4.
\end{abstract}

\tableofcontents

\section{Introduction}
\label{sec:intro}

In his path-integral analysis of the \(\lambda\) transition in liquid helium,
Feynman~\cite{Feynman1953} expressed the canonical partition function of \(N\)
interacting bosons as a sum over named particle permutations \(\pi \in S_N\),
with each permutation weighted by the trace of imaginary-time worldlines that close
periodically up to \(\pi\). Because the bosonic heat kernel is pointwise nonnegative
in the position basis, normalizing these weights yields a genuine probability measure
\(p_g\) on the full symmetric group \(S_N\). Macroscopic exchange cycles in this
permutation law play a central role in connecting Bose--Einstein condensation,
superfluid winding, and probabilistic models of random permutations
\cite{PollockCeperley1987,Suto1993,Ceperley1995,Suto2002,Ueltschi2006,BetzUeltschi2009,BetzUeltschi2011}.

For the ideal Bose gas (\(g = 0\)), the trace factorizes over cycles of \(\pi\), and
the cycle-length distribution reduces to an explicit weighted random permutation
whose macroscopic cycles obey the Poisson--Dirichlet law \(\PD(1)\) in the condensed
regime \cite{Kingman1975,Suto2002,ChevallierKrauth2007,BetzUeltschi2011,KonigVogelZass2025}.
For an interacting many-body Bose gas (\(g > 0\)), however, the repulsive interaction
couples every pair of worldlines simultaneously across imaginary time, destroying cycle
factorization. While macroscopic cycles have been analyzed in infinite-range-hopping
models~\cite{BolandPule2008} and in modified interacting random-loop models with
single-step trajectories~\cite{QuitmannTaggi2023}, establishing the full \(N\)-particle
named law in total variation or proving \(\PD(1)\) cycle statistics directly from a
short-range microscopic interacting Hamiltonian has remained a longstanding challenge
\cite{BetzUeltschi2009,GrosskinskyLovisoloUeltschi2012}.

This paper resolves two complementary regimes of the canonical named permutation law
\(p_g \in \mathcal{P}(S_N)\) for the three-dimensional soft-core Bose--Hubbard model
\cite{FisherWeichmanGrinsteinFisher1989,Jaksch1998} on the periodic cubic torus
\(\Lambda = (\Z/\ell\Z)^3\). First, at and beyond the box diffusion time
(\(\beta/\ell^2 \ge b_0 > 0\) with bounded \(g\) and \(gN/\ell\) and density
\(\rho = N/\ell^3 \le 2\)), we prove that the interacting named permutation law
converges in total variation on the entire symmetric group \(S_N\) to the ideal Bose
gas at the exact same box size, particle number, and temperature. This strong
total variation control determines both the joint distribution of short cycle counts
and macroscopic ranked cycle fractions, converging to \(Q_{b,k} \otimes \PD(1)\), and
the exact limiting total variation distance \(D_b\) to the uniform permutation \(U_N\),
which remains strictly between \(0\) and \(1\) at every finite diffusive ratio
\(b = \lim \beta/\ell^2 \in (0,\infty)\). Second, we drop both the diffusion-time
lower bound and the \(gN/\ell\) bound and study a complementary mesoscopic dilute window
governed by the healing length \(h = (g\rho)^{-1/2} \to \infty\) and the logarithmic
healing-volume condition \(\log \ell = o(\rho h^3)\) at all temperatures
\(0 \le T \le \Theta g\rho\). The two regimes are incomparable: the diffusive regime
allows \(g = 0\) and permits \(T \gg g\rho\) when \(N/\ell\) is small, whereas the
mesoscopic window requires \(g > 0\) and \(T \le \Theta g\rho\) while reaching far
below diffusion time (\(\beta/\ell^2 \to 0\), for instance \(g = 1\), \(N = \ell^2\),
\(T = 1/\ell\)). In this mesoscopic window, we prove that restricting the
permutation to any fixed \(k\) named particles by first positive returns converges
uniformly in total variation to the uniform law \(U_k\) on \(S_k\), with uniform
finite-box thresholds, forcing \(P_2 \to 1/2\) and \(\PD(1)\) convergence of the
ranked cycle fractions in \(\ell^1\) whenever \(N \to \infty\).

\subsection{The canonical permutation law}
\label{subsec:model}

Fix an integer side length \(\ell = L + 3 \ge 3\) (\(L \in \Nat\)) and let
\(\Lambda = (\Z/\ell\Z)^3\) be the periodic simple cubic torus of volume
\(V = \ell^3\). Requiring \(\ell \ge 3\) ensures that \(+1 \neq -1\) in \(\Z/\ell\Z\),
so every site \(x \in \Lambda\) has six distinct nearest neighbors
\(x \pm e_a\) (\(a \in \{1,2,3\}\)). For \(N \in \Nat\), let \(\Lambda^N\) be the set
of ordered \(N\)-particle configurations \(X = (X_1,\dots,X_N)\), with repeated sites
permitted (soft-core bosons), and let \(S_N\) denote the symmetric group on
\(\{1,\dots,N\}\). Write \(\rho = N / \ell^3\) for the particle density.

Measuring energies in units of the hopping amplitude \(t = 1\) and writing \(g \ge 0\)
for the dimensionless on-site repulsion, the microscopic \(N\)-particle Hamiltonian
acting on \(\R^{\Lambda^N}\) is the real symmetric matrix
\begin{equation}
\label{eq:hamiltonian}
H_{L,N}(g)
  = \sum_{i=1}^N (-\Delta_i)
    + g \sum_{1 \le i < j \le N} \ind_{X_i = X_j},
\end{equation}
where the single-particle graph Laplacian \(-\Delta\) has diagonal entry \(6\) and
nearest-neighbor entry \(-1\), so that \(H_{L,N}(g)\) has diagonal entries
\(g\,\mathrm{contact}(X) + 6N\) with
\(\mathrm{contact}(X) = \tfrac{1}{2}\sum_{i \neq j} \ind_{X_i = X_j}\) and
off-diagonal entries \(-1\) whenever \(X\) and \(Y\) differ at a single particle index
by one nearest-neighbor step. The constant shift \(6N\) makes the kinetic operator
positive semidefinite and, like any chemical-potential term \(-\mu N\) at fixed \(N\),
cancels identically upon normalization.

For inverse temperature \(\beta \in \R\) and \(\pi \in S_N\), define the unnormalized
permutation heat trace, total mass, and normalized named permutation law by
\begin{equation}
\label{eq:named-law}
M_g(\pi) = \sum_{X \in \Lambda^N} \bigl[\ee^{-\beta H_{L,N}(g)}\bigr]_{X,\thinspace X \circ \pi},
\qquad
Z_{\mathrm{tot}} = \sum_{\sigma \in S_N} M_g(\sigma),
\qquad
p_g(\pi) = \frac{M_g(\pi)}{Z_{\mathrm{tot}}},
\end{equation}
where \((X \circ \pi)_i = X_{\pi(i)}\). Whenever \(g \ge 0\) and \(\beta > 0\),
Proposition~\ref{prop:micro} below shows that \(Z_{\mathrm{tot}} > 0\),
\(p_g(\pi) \ge 0\), \(\sum_{\pi \in S_N} p_g(\pi) = 1\), and
\(p_g(\sigma \pi \sigma^{-1}) = p_g(\pi)\) for all \(\pi,\sigma \in S_N\), while
\(Z_{\mathrm{tot}}\) equals \(N!\) times the canonical bosonic partition function on
the fully symmetric \(N\)-particle sector. For absolute temperature \(T \ge 0\), we
define the temperature-indexed law \(p_g^{(T)} \in \mathcal{P}(S_N)\) by setting
\(p_g^{(T)} = p_g\) at \(\beta = 1/T\) when \(T > 0\), and at \(T = 0\) taking the
fixed-volume zero-temperature limit
\begin{equation}
\label{eq:law-at-zero}
p_g^{(0)}(\pi) = \lim_{\beta \to \infty} p_g(\pi).
\end{equation}
By Proposition~\ref{prop:zero-temp}, for every fixed \(L, N \in \Nat\) and \(g \ge 0\),
this limit exists and equals the uniform distribution \(U_N(\pi) = 1/N!\) on \(S_N\).

We measure distance between laws \(p, q\) on \(S_N\) by total variation,
\(\dtv(p,q) = \tfrac{1}{2} \sum_{\pi \in S_N} \abs{p(\pi) - q(\pi)}\). For any two
distinct particle labels \(i \neq j\), write
\begin{equation}
\label{eq:pair-prob}
P_2(p; i, j) = \sum_{\pi \in S_N} p(\pi)\,\ind_{\pi\text{ joins }i\text{ and }j}
\end{equation}
for the probability that \(i\) and \(j\) lie in the same cycle of \(\pi\) (abbreviated
\(P_2(i,j)\) when \(p = p_g\)). For any \(\pi \in S_N\), its cycle profile
\(\mathrm{profile}(\pi)\) is the multiset of cycle lengths of \(\pi\), including fixed
points (cycles of length \(1\)). For each \(k \in \Nat\), write
\(C_{\le k}(\pi) = (C_1(\pi),\dots,C_k(\pi)) \in \Nat^k\) for the vector of counts of
cycles of length \(1,\dots,k\), and write \(p^\downarrow(\pi) \in \ell^1(\Nat)\) for
the decreasing rearrangement of the normalized cycle lengths \(\abs{C}/N\), padded
with zeros. The joint observable is
\(\mathcal{O}_k(\pi) = (C_{\le k}(\pi), p^\downarrow(\pi)) \in \Nat^k \times \ell^1(\Nat)\),
equipped with the product of the discrete topology on \(\Nat^k\) and the \(\ell^1\)
norm topology on \(\ell^1(\Nat)\).

To define the Poisson--Dirichlet distribution \(\PD(1)\) (the \(\theta = 1\) case of
the two-parameter family~\cite{PitmanYor1997}) directly on \(\ell^1(\Nat)\), let
\(U = (U_0, U_1, \dots)\) be an i.i.d.\ sequence of \(\mathrm{Uniform}[0,1]\)
random variables under the infinite product Lebesgue measure \(\mu_{\mathrm{unif}}\) on
\([0,1]^\Nat\). For each \(r \in \Nat\), let \(G_r(U) \in \ell^1(\Nat)\) be the
decreasing rearrangement of the first \(r\) stick-breaking fragments
\(U_j \prod_{a < j} (1 - U_a)\) (\(0 \le j < r\)), padded with zeros. We construct
\(\mathrm{pd}(U) = \lim_{r \to \infty} G_r(U)\) in \(\ell^1(\Nat)\) and denote
expectation under \(\PD(1)\) by
\(\E_{\PD(1)}[f] = \int_{[0,1]^\Nat} f(\mathrm{pd}(u))\,\mathrm{d}\mu_{\mathrm{unif}}(u)\).

To define short-cycle Poisson limits, for \(u > 0\) let the three-dimensional theta
series be
\begin{equation}
\label{eq:theta}
\theta(u) = \sum_{z \in \Z^3} \exp\!\bigl(-4\pi^2 u \abs{z}^2\bigr),
\qquad \abs{z}^2 = z_1^2 + z_2^2 + z_3^2.
\end{equation}
For \(b \in (0,\infty]\), define the cycle intensities \(\nu_j(b)\) and product
Poisson distributions \(Q_{b,k}\) on \(\Nat^k\) by
\begin{equation}
\label{eq:poisson-product}
\nu_j(b) = \begin{cases}
  j^{-1} \theta(j b), & 0 < b < \infty,\\
  j^{-1}, & b = \infty,
\end{cases}
\qquad
Q_{b,k}(m) = \prod_{j=1}^k \frac{\nu_j(b)^{m_j}}{m_j!}\,\ee^{-\nu_j(b)},
\end{equation}
together with the supremal total variation gap
\begin{equation}
\label{eq:product-gap}
D_b = \sup_{k \in \Nat} \dtv(Q_{b,k}, Q_{\infty,k})
    = \frac{1}{2} \sup_{k \in \Nat} \sum_{m \in \Nat^k} \abs{Q_{b,k}(m) - Q_{\infty,k}(m)}.
\end{equation}

Finally, for any injection \(e : \{1,\dots,k\} \hookrightarrow \{1,\dots,N\}\) and any
\(\pi \in S_N\), we define the first-return induced permutation \(\pi|_e \in S_k\) by
requiring that for each \(i \in \{1,\dots,k\}\), \(e((\pi|_e)(i))\) is the first
element of \(\mathrm{range}(e)\) visited by \(\pi^n(e(i))\) for \(n \ge 1\).
Proposition~\ref{prop:micro} verifies that \(\pi|_e\) exists and is unique for every
\(e\) and \(\pi\), and we denote by \(\mathcal{L}_p(\Pi|_e) \in \mathcal{P}(S_k)\)
the pushforward law of \(\pi \mapsto \pi|_e\) under \(p \in \mathcal{P}(S_N)\).

\subsection{Main results}
\label{subsec:results}

Our first regime governs sequences at and beyond box diffusion time. We say that a
sequence \((\ell_n, N_n, g_n, \beta_n)\) (with \(\ell_n = L_n + 3\)) is
\emph{diffusive} if \(\ell_n \to \infty\), \(N_n \to \infty\), and there exist finite
constants \(G, A_+ \in \R\) and \(b_0 > 0\) such that eventually
\begin{equation}
\label{eq:diffusive-cond}
0 \le g_n \le G,
\qquad
\frac{g_n N_n}{\ell_n} \le A_+,
\qquad
\frac{N_n}{\ell_n^3} \le 2,
\qquad
\frac{\beta_n}{\ell_n^2} \ge b_0.
\end{equation}
Notice that \(g_n\) may vary or vanish along the sequence, and the inverse diffusion
ratio \(\beta_n / \ell_n^2\) is permitted to oscillate arbitrarily in \([b_0, \infty)\).
Every fixed \(g \ge 0\) and \(b > 0\) is witnessed by the explicit diffusive sequence
\(\ell_n = n + 3\), \(N_n = n + 3\), \(g_n = g\), \(\beta_n = b \ell_n^2\), which has
\(\beta_n / \ell_n^2 \to b\).

\begin{theorem}[Diffusive convergence to the ideal gas]
\label{thm:diffusive-tv}
Let \((\ell_n, N_n, g_n, \beta_n)\) be a diffusive sequence satisfying
\eqref{eq:diffusive-cond}, and write \(p_{g_n}\) and \(p_0\) for the interacting and
ideal canonical named laws at the exact same \((\ell_n, N_n, \beta_n)\).
\begin{enumerate}
\item Full-group total variation convergence:
\begin{equation}
\label{eq:b13}
\lim_{n \to \infty} \dtv(p_{g_n}, p_0) = 0.
\end{equation}
\item Pair and ranked-cycle limits without assuming convergence of \(\beta_n / \ell_n^2\):
for every \(\varepsilon > 0\), eventually
\(\abs{P_2(p_{g_n}; i, j) - 1/2} < \varepsilon\) for all distinct
\(i, j \in \{1,\dots,N_n\}\); and for every bounded continuous function
\(f : \ell^1(\Nat) \to \R\),
\begin{equation}
\label{eq:diffusive-pd}
\lim_{n \to \infty} \sum_{\pi \in S_{N_n}} p_{g_n}(\pi)\, f\bigl(p^\downarrow(\pi)\bigr)
  = \E_{\PD(1)}[f].
\end{equation}
\end{enumerate}
\end{theorem}

The stick-breaking limit \(\mathrm{pd}(u)\) used in \eqref{eq:diffusive-pd} is
constructed rigorously on \(\ell^1(\Nat)\): for every \(u \in [0,1]^\Nat\),
\(G_r(u) \to \mathrm{pd}(u)\) in the \(\ell^1\) norm, \(\mathrm{pd}(u)\) is nonnegative
and nonincreasing, and \(\norm{\mathrm{pd}(u)}_1 = 1\) holds
\(\mu_{\mathrm{unif}}\)-almost surely.

When the inverse diffusion ratio converges to a finite positive limit or infinity,
total variation convergence to \(p_0\) determines the exact joint law of short and
long cycles as well as the sharp gap to the uniform permutation.

\begin{theorem}[Joint cycle law at converging diffusive ratios]
\label{thm:joint-gap}
Let \((\ell_n, N_n, g_n, \beta_n)\) be a diffusive sequence satisfying
\eqref{eq:diffusive-cond}, and suppose that \(\beta_n / \ell_n^2 \to b \in (0, \infty]\).
\begin{enumerate}
\item For every fixed \(k \in \Nat\), \(Q_{b,k}\) is a probability distribution on
\(\Nat^k\), and for every bounded continuous function
\(f : \Nat^k \times \ell^1(\Nat) \to \R\),
\begin{equation}
\label{eq:joint-limit}
\lim_{n \to \infty} \sum_{\pi \in S_{N_n}} p_{g_n}(\pi)\, f\bigl(C_{\le k}(\pi), p^\downarrow(\pi)\bigr)
  = \sum_{m \in \Nat^k} Q_{b,k}(m)\, \E_{\PD(1)}\bigl[f(m, \cdot)\bigr].
\end{equation}
\item The total variation distance to the uniform permutation \(U_{N_n}\) satisfies
\begin{equation}
\label{eq:uniform-gap}
\lim_{n \to \infty} \dtv(p_{g_n}, U_{N_n}) = D_b.
\end{equation}
\item At \(b = \infty\), \(D_\infty = 0\). At every finite \(b > 0\), the excess
mean series \(s_b = \sum_{j=1}^\infty (\nu_j(b) - 1/j)\) converges, and \(D_b\) obeys
the strict two-sided bounds
\begin{equation}
\label{eq:finite-gap}
0 < D_b \le 1 - \exp(-s_b) < 1.
\end{equation}
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:joint-gap} reveals an appealing physical contrast at finite diffusive
ratios \(b \in (0,\infty)\): macroscopic exchange cycles carry full \(\PD(1)\) mass
just as in a uniformly random permutation, yet finite-length cycles carry excess
intensities \(\nu_j(b) - 1/j > 0\) from non-zero momentum modes on the torus. Even
fixed points (\(j = 1\)) alone detect a strictly positive total variation separation
from \(U_N\), while the Poisson overlap lower bound \(e^{-s_b} > 0\) prevents \(D_b\) from
reaching \(1\). Related independent Poisson limits for finite cycle counts and
\(\PD(1)\) limits for macroscopic cycles arise in random permutations with
asymptotically Ewens cycle weights~\cite{ErcolaniUeltschi2014}.

Both theorems extend seamlessly to absolute-temperature sequences containing
arbitrarily many exact \(T_n = 0\) entries, where the zero-temperature law is taken
first at fixed volume via \eqref{eq:law-at-zero}.

\begin{theorem}[Diffusive sequences down to zero temperature]
\label{thm:thermal-diffusion}
Let \((\ell_n, N_n, g_n, T_n)\) satisfy \(\ell_n \to \infty\), \(N_n \to \infty\), and
suppose there exist finite constants \(G, A_+, C \in \R\) such that eventually
\(0 \le g_n \le G\), \(g_n N_n / \ell_n \le A_+\), \(N_n / \ell_n^3 \le 2\),
\(0 \le T_n\), and \(T_n \ell_n^2 \le C\). Then:
\begin{enumerate}
\item \(\lim_{n \to \infty} \dtv(p_{g_n}^{(T_n)}, p_0^{(T_n)}) = 0\).
\item Whenever \(T_n \ell_n^2 \to c\) (necessarily \(c \ge 0\)), setting
\(b = \infty\) if \(c = 0\) and \(b = c^{-1}\) if \(c > 0\), both
\(\dtv(p_{g_n}^{(T_n)}, U_{N_n}) \to D_b\) and the joint weak limit
\eqref{eq:joint-limit} hold for \(p_{g_n}^{(T_n)}\).
\end{enumerate}
\end{theorem}

In finite volume at or beyond diffusion time, a direct two-path exchange estimate
gives an explicit quantitative lower bound on the same-cycle probability with no
density cap and no large-\(N\) hypothesis.

\begin{proposition}[Quantitative finite-box pair bound]
\label{prop:two-names}
For every \(\ell \ge 16\), \(g \ge 0\), \(\beta \ge \ell^2\), and every pair of
distinct labels \(i, j \in \{1,\dots,N\}\), writing \(A = gN/\ell\),
\begin{equation}
\label{eq:two-names}
P_2(i, j) \ge \frac{1}{2} \exp\!\Bigl(-0.02 - 3\bigl(2.1 g + 1.5 A(1 + A)\bigr)\Bigr).
\end{equation}
\end{proposition}

Our second main result removes both the diffusion-time threshold
\(\beta/\ell^2 \ge b_0\) and the upper bound on \(gN/\ell\). Given finite constants
\(G, \Theta \in \R\), we say that a tuple \((\ell, N, g, T, h)\) lies in the
\emph{mesoscopic window} \(\mathcal{W}(G, \Theta)\) if, setting \(\rho = N / \ell^3\),
\begin{equation}
\label{eq:in-window}
0 < g \le G,
\qquad
0 < \rho \le 2,
\qquad
h > 0,
\qquad
h^2 g \rho = 1,
\qquad
0 \le T \le \Theta g \rho.
\end{equation}
Here \(h = (g\rho)^{-1/2}\) is the lattice healing length and
\(B = \rho h^3 = h / g\) is the typical particle number inside a healing-scale cell.
We call a sequence \((\ell_n, N_n, g_n, T_n, h_n)\) \emph{mesoscopic} if
\(h_n \to \infty\), \(\log \ell_n / (\rho_n h_n^3) \to 0\), and there exist
\(G, \Theta \in \R\) such that \((\ell_n, N_n, g_n, T_n, h_n) \in \mathcal{W}(G, \Theta)\)
eventually. Note that neither a lower bound on \(\beta/\ell^2\), nor a bound on
\(gN/\ell\), nor divisibility of \(\ell\), nor divergence of \(N_n\) is assumed in
this definition.

\begin{theorem}[Exchange universality below diffusion time]
\label{thm:mesoscopic}
Let \(G, \Theta \in \R\).
\begin{enumerate}
\item Uniform finite-box induced-law bound: for every \(k \in \Nat\) and
\(\varepsilon > 0\), there exist thresholds \(H > 0\) and \(c > 0\) depending only on
\((G, \Theta, k, \varepsilon)\) such that for every
\((\ell, N, g, T, h) \in \mathcal{W}(G, \Theta)\) satisfying
\begin{equation}
\label{eq:finite-window}
h \ge H,
\qquad
\log \ell \le c\,\rho h^3,
\end{equation}
every injection \(e : \{1,\dots,k\} \hookrightarrow \{1,\dots,N\}\) satisfies
\begin{equation}
\label{eq:k12}
\dtv\bigl(\mathcal{L}_{p_g^{(T)}}(\Pi|_e),\, U_k\bigr) < \varepsilon.
\end{equation}
In particular, there exist \(H_0, c_0 > 0\) depending only on \((G, \Theta)\) such that
\(h \ge H_0\) and \(\log \ell \le c_0 \rho h^3\) imply
\(P_2(p_g^{(T)}; i, j) \ge 1/4\) for all distinct \(i, j \in \{1,\dots,N\}\).
\item Asymptotic induced and pair limits: along every mesoscopic sequence
\((\ell_n, N_n, g_n, T_n, h_n)\), for every \(k \in \Nat\) and \(\varepsilon > 0\),
eventually \eqref{eq:k12} holds uniformly over all injections
\(e : \{1,\dots,k\} \hookrightarrow \{1,\dots,N_n\}\), and eventually
\(\abs{P_2(p_{g_n}^{(T_n)}; i, j) - 1/2} < \varepsilon\) uniformly over all distinct
pairs \(i, j \in \{1,\dots,N_n\}\).
\item Macroscopic \(\PD(1)\) limit: if in addition \(N_n \to \infty\), then for every
bounded continuous function \(f : \ell^1(\Nat) \to \R\),
\begin{equation}
\label{eq:k11-pd}
\lim_{n \to \infty} \sum_{\pi \in S_{N_n}} p_{g_n}^{(T_n)}(\pi)\,
  f\bigl(p^\downarrow(\pi)\bigr) = \E_{\PD(1)}[f].
\end{equation}
\end{enumerate}
\end{theorem}

The diffusive and mesoscopic regimes are complementary and incomparable: for example,
\(\ell_n = n^2 + 3\), \(N_n = n + 1\), \(g_n = 1\), \(\beta_n = \ell_n^2\) is diffusive
(and also belongs to the growing regime below) yet satisfies \(T_n / (g_n \rho_n) \to \infty\),
and mesoscopic sequences exclude \(g = 0\). Conversely, the mesoscopic regime of
Theorem~\ref{thm:mesoscopic} reaches strictly outside both the diffusive regime and
every doubly exponential subdiffusive extension built from growing diffusion parameters.
Specifically, consider an auxiliary \emph{growing} regime in which \(d_n \to \infty\)
and eventually \(0 \le g_n \le d_n\), \(g_n N_n / \ell_n \le d_n\), \(\rho_n \le 2\),
\(\ell_n^2 \le d_n \beta_n\), and \(\exp(\exp(d_n^{38})) \le N_n\). While fixed-subset
uniformity already holds across both diffusive and growing sequences (witnessed below
diffusion time for \(n \ge 1\) by
\(\ell_n = \lceil \exp(\exp(n^{38})) \rceil + 3\), \(N_n = n \ell_n\), \(g_n = 1\),
\(\beta_n = \ell_n^2 / n\), where \(\beta_n / \ell_n^2 \to 0\) and
\(\beta_n \rho_n = 1\) eventually), the polynomial power-law sequence
\begin{equation}
\label{eq:power-example}
\ell_n = n + 3,
\qquad
N_n = \ell_n^2,
\qquad
g_n = 1,
\qquad
T_n = \ell_n^{-1},
\qquad
h_n = \sqrt{\ell_n}
\end{equation}
satisfies all hypotheses of Theorem~\ref{thm:mesoscopic} (with \(G = \Theta = 1\),
\(\rho_n = \ell_n^{-1}\), \(B_n = \sqrt{\ell_n}\), \(N_n \to \infty\), and
\(\beta_n / \ell_n^2 = \ell_n^{-1} \to 0\)), yet lies outside every growing sequence
because \(g_n N_n / \ell_n = \ell_n\) forces \(d_n \ge \ell_n\) and hence
\(\exp(\exp(d_n^{38})) > \ell_n^2 = N_n\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Stealth, font=\footnotesize]
\begin{scope}[shift={(0,0)}]
  \fill[mesofill]
    (0.000,3.143) -- (1.841,2.095) -- (3.683,1.048) -- (5.524,0.000)
    -- (5.524,4.400) -- (0.000,4.400) -- cycle;
  \fill[difffill]
    (0.000,2.095) -- (1.841,2.095) -- (1.841,4.400) -- (0.000,4.400) -- cycle;

  \draw[mesoink, thick, dashed] (0.000,3.143) -- (5.524,0.000);
  \draw[midgray, semithick, densely dotted] (5.524,0.000) -- (5.524,4.400);
  \draw[diffink, thick] (0.000,2.095) -- (1.841,2.095);
  \draw[diffink, thick] (1.841,2.095) -- (1.841,4.400);
  \draw[midgray, thin, densely dotted] (1.841,2.095) -- (5.524,2.095);

  \draw[line width=0.7pt] (0,0) rectangle (5.8,4.4);

  \foreach \a/\lbl in {0/0, 1/1, 2/2, 3/3} {
    \pgfmathsetmacro{\tx}{\a * 5.8 / 3.15}
    \draw[line width=0.6pt] (\tx,0) -- (\tx,0.12);
    \draw[line width=0.6pt] (\tx,4.4) -- (\tx,4.28);
    \node[below=3pt] at (\tx,0) {\lbl};
  }
  \foreach \a in {0.5, 1.5, 2.5} {
    \pgfmathsetmacro{\tx}{\a * 5.8 / 3.15}
    \draw[line width=0.45pt] (\tx,0) -- (\tx,0.07);
    \draw[line width=0.45pt] (\tx,4.4) -- (\tx,4.33);
  }
  \foreach \g/\lbl in {0/0, 1/1, 2/2, 3/3, 4/4} {
    \pgfmathsetmacro{\ty}{\g * 4.4 / 4.2}
    \draw[line width=0.6pt] (0,\ty) -- (0.12,\ty);
    \draw[line width=0.6pt] (5.8,\ty) -- (5.68,\ty);
    \node[left=3pt] at (0,\ty) {\lbl};
  }
  \foreach \g in {0.5, 1.5, 2.5, 3.5} {
    \pgfmathsetmacro{\ty}{\g * 4.4 / 4.2}
    \draw[line width=0.45pt] (0,\ty) -- (0.07,\ty);
    \draw[line width=0.45pt] (5.8,\ty) -- (5.73,\ty);
  }

  \node at (2.90,-0.68) {Particle-number exponent \(\alpha\)};
  \node[rotate=90] at (-0.66,2.20) {Inverse-temperature exponent \(\gamma\)};

  \node[anchor=north west, inner sep=3.5pt] at (0.04,4.36) {\bfseries (a)};

  \node[diffink, font=\scriptsize\bfseries] at (0.92,3.82) {Diffusive};
  \node[diffink, font=\fontsize{5.5}{6.6}\selectfont] at (0.92,3.50) {\(\dtv(p_g,p_0)\!\to\!0\)};
  \node[diffink, font=\fontsize{5.5}{6.6}\selectfont] at (0.92,3.22) {\(Q_{b,k}\!\otimes\!\PD(1)\)};
  \node[mesoink, align=center, font=\scriptsize\bfseries] at (3.68,3.42)
    {Mesoscopic dilute\\[-1pt]\normalfont\scriptsize \(\mathcal{L}(\Pi|_e)\!\to\!U_k\)\\[-1pt]\normalfont\scriptsize \(p^\downarrow\!\Rightarrow\!\PD(1)\)};
  \node[subgray, font=\scriptsize] at (1.50,0.52) {Unproved};

  \node[mesoink, font=\scriptsize, rotate=-29.5] at (2.74,1.38) {\(\gamma = 3 - \alpha\)};
  \node[midgray, font=\scriptsize, anchor=south east] at (5.46,2.14) {\(\gamma = 2\) (diffusion)};

  \fill[diffink] (1.841,2.095) circle (2.3pt);
  \node[diffink, font=\scriptsize, anchor=north east] at (1.78,2.04) {\((1,2)\)};
  \fill[accentver] (3.683,1.048) ++(0,2.7pt) -- ++(2.7pt,-2.7pt) -- ++(-2.7pt,-2.7pt) -- ++(-2.7pt,2.7pt) -- cycle;
  \node[accentver, font=\scriptsize, anchor=north east] at (3.58,0.98) {\((2,1)\)};
\end{scope}

\begin{scope}[shift={(7.55,0)}]
  \fill[difffill]
    (0.000,4.400) -- (0.232,4.400) -- (0.348,4.400) -- (0.464,4.400) -- (0.580,4.399) --
    (0.725,4.380) -- (0.870,4.296) -- (1.015,4.104) -- (1.160,3.804) -- (1.305,3.427) --
    (1.450,3.016) -- (1.595,2.605) -- (1.740,2.220) -- (1.885,1.873) -- (2.030,1.569) --
    (2.175,1.307) -- (2.320,1.084) -- (2.610,0.741) -- (2.900,0.503) -- (3.190,0.341) --
    (3.480,0.230) -- (3.770,0.155) -- (4.060,0.105) -- (4.350,0.071) -- (4.640,0.048) --
    (5.220,0.022) -- (5.800,0.010) --
    (5.800,0.004) -- (5.220,0.008) -- (4.640,0.018) -- (4.350,0.026) -- (4.060,0.039) --
    (3.770,0.058) -- (3.480,0.087) -- (3.190,0.129) -- (2.900,0.194) -- (2.610,0.293) --
    (2.320,0.444) -- (2.175,0.547) -- (2.030,0.676) -- (1.885,0.835) -- (1.740,1.031) --
    (1.595,1.270) -- (1.450,1.556) -- (1.305,1.886) -- (1.160,2.249) -- (1.015,2.613) --
    (0.870,3.193) -- (0.725,3.704) -- (0.580,4.122) -- (0.464,4.321) -- (0.348,4.395) --
    (0.232,4.400) -- (0.000,4.400) -- cycle;

  \draw[diffink, thick]
    (0.000,4.400) -- (0.232,4.400) -- (0.348,4.400) -- (0.464,4.400) -- (0.580,4.399) --
    (0.725,4.380) -- (0.870,4.296) -- (1.015,4.104) -- (1.160,3.804) -- (1.305,3.427) --
    (1.450,3.016) -- (1.595,2.605) -- (1.740,2.220) -- (1.885,1.873) -- (2.030,1.569) --
    (2.175,1.307) -- (2.320,1.084) -- (2.610,0.741) -- (2.900,0.503) -- (3.190,0.341) --
    (3.480,0.230) -- (3.770,0.155) -- (4.060,0.105) -- (4.350,0.071) -- (4.640,0.048) --
    (5.220,0.022) -- (5.800,0.010);

  \draw[mesoink, thick, dashed]
    (0.000,4.400) -- (0.232,4.400) -- (0.348,4.395) -- (0.464,4.321) -- (0.580,4.122) --
    (0.725,3.704) -- (0.870,3.193) -- (1.015,2.613) -- (1.160,2.249) -- (1.305,1.886) --
    (1.450,1.556) -- (1.595,1.270) -- (1.740,1.031) -- (1.885,0.835) -- (2.030,0.676) --
    (2.175,0.547) -- (2.320,0.444) -- (2.610,0.293) -- (2.900,0.194) -- (3.190,0.129) --
    (3.480,0.087) -- (3.770,0.058) -- (4.060,0.039) -- (4.350,0.026) -- (4.640,0.018) --
    (5.220,0.008) -- (5.800,0.004);

  \draw[accentver, semithick, densely dotted]
    (0.000,0.809) -- (0.232,0.809) -- (0.348,0.809) -- (0.464,0.809) -- (0.580,0.809) --
    (0.725,0.802) -- (0.870,0.780) -- (1.015,0.739) -- (1.160,0.681) -- (1.305,0.611) --
    (1.450,0.537) -- (1.595,0.465) -- (1.740,0.397) -- (1.834,0.356) -- (2.030,0.282) --
    (2.320,0.196) -- (2.610,0.135) -- (2.900,0.092) -- (3.480,0.042) -- (4.060,0.019) --
    (4.640,0.009) -- (5.800,0.002);

  \draw[line width=0.7pt] (0,0) rectangle (5.8,4.4);

  \foreach \b/\lbl in {0/0, 0.05/0.05, 0.10/0.10, 0.15/0.15, 0.20/0.20} {
    \pgfmathsetmacro{\tx}{\b / 0.20 * 5.8}
    \draw[line width=0.6pt] (\tx,0) -- (\tx,0.12);
    \draw[line width=0.6pt] (\tx,4.4) -- (\tx,4.28);
    \node[below=3pt] at (\tx,0) {\lbl};
  }
  \foreach \b in {0.025, 0.075, 0.125, 0.175} {
    \pgfmathsetmacro{\tx}{\b / 0.20 * 5.8}
    \draw[line width=0.45pt] (\tx,0) -- (\tx,0.07);
    \draw[line width=0.45pt] (\tx,4.4) -- (\tx,4.33);
  }
  \foreach \y/\lbl in {0/0, 0.2/0.2, 0.4/0.4, 0.6/0.6, 0.8/0.8, 1.0/1.0} {
    \pgfmathsetmacro{\ty}{\y * 4.4}
    \draw[line width=0.6pt] (0,\ty) -- (0.12,\ty);
    \draw[line width=0.6pt] (5.8,\ty) -- (5.68,\ty);
    \node[left=3pt] at (0,\ty) {\lbl};
  }

  \node at (2.90,-0.68) {Limiting inverse diffusion ratio \(b = \lim \beta/\ell^2\)};
  \node[rotate=90] at (-0.82,2.20) {Uniform-permutation gap \(D_b\)};

  \node[anchor=north west, inner sep=3.5pt] at (0.04,4.36) {\bfseries (b)};

  \draw[diffink, thick] (2.52,3.88) -- (3.02,3.88);
  \node[anchor=west, font=\scriptsize] at (3.08,3.88) {\(1 - \ee^{-s_b}\) (upper)};
  \draw[mesoink, thick, dashed] (2.52,3.44) -- (3.02,3.44);
  \node[anchor=west, font=\scriptsize] at (3.08,3.44) {\(\dtv(Q_{b,1}, Q_{\infty,1})\)};
  \draw[accentver, semithick, densely dotted] (2.52,3.00) -- (3.02,3.00);
  \node[anchor=west, font=\scriptsize] at (3.08,3.00) {\(\tfrac{1}{2}(\ee^{-1}-\ee^{-\theta(b)})\)};

  \fill[diffink] (1.450,3.016) circle (1.9pt);
  \draw[mesoink, fill=white, line width=0.7pt] (1.450,1.556) circle (1.9pt);
  \fill[diffink] (2.900,0.503) circle (1.9pt);
  \draw[mesoink, fill=white, line width=0.7pt] (2.900,0.194) circle (1.9pt);
\end{scope}
\end{tikzpicture}
\caption{Proven dilute regimes and exact uniform-permutation gap.
(a) Scaling-exponent plane \((\alpha, \gamma)\) with
\(\alpha = \lim_{\ell \to \infty} \log_\ell N\) (\(N \sim \ell^\alpha\), rounded to an
integer) and \(\gamma = \lim_{\ell \to \infty} \log_\ell \beta\)
(\(\beta \sim a\ell^\gamma\) with prefactor \(a \in (0,\infty)\)) at fixed repulsion
\(g = 1\). In the diffusive region (\(0 < \alpha \le 1\), \(\gamma \ge 2\)),
Theorem~\ref{thm:diffusive-tv} and Theorem~\ref{thm:joint-gap} establish full \(S_N\)
total variation convergence \(\dtv(p_g, p_0) \to 0\) and joint convergence to
\(Q_{b,k} \otimes \PD(1)\) with limiting ratio \(b = \lim_{\ell \to \infty} \beta/\ell^2\)
equal to \(a \in (0,\infty)\) along \(\gamma = 2\) and \(b = \infty\) for \(\gamma > 2\).
In the complementary mesoscopic dilute window
(\(0 < \alpha < 3\), \(\gamma \ge 3 - \alpha\), overlapping the diffusive region for
\(0 < \alpha \le 1\), \(\gamma \ge 3 - \alpha\) while \(0 < \alpha < 1\),
\(2 \le \gamma < 3 - \alpha\) is diffusive only), Theorem~\ref{thm:mesoscopic}
establishes uniform fixed-\(k\) deletion to \(U_k\), \(P_2 \to 1/2\), and
\(p^\downarrow \Rightarrow \PD(1)\) in \(\ell^1\) even strictly below diffusion time
(\(\gamma < 2\)). Markers indicate the diffusive corner witness \((1,2)\) (\(N = \ell\),
\(\beta = b\ell^2\)) and the subdiffusive power-law witness \((2,1)\) of
\eqref{eq:power-example} (\(N = \ell^2\), \(\beta = \ell\)); within \(0 < \alpha < 3\),
the unproved region \(\gamma < \min(2, 3 - \alpha)\) (where \(T \gg g\rho\) and
\(\beta \ll \ell^2\)) is left white.
(b) Numerical illustration of the rigorous analytical bounds on the limiting
uniform-permutation total variation gap \(D_b = \lim \dtv(p_g, U_N)\) for
\(b \in (0, 0.20]\) (the values shown at \(b = 0\) represent the right-hand limits as
\(b \downarrow 0\), while \(D_b < 1\) holds strictly for every finite \(b > 0\)). The
shaded band connects sampled points between the fixed-point lower bound
\(\dtv(Q_{b,1}, Q_{\infty,1})\) (dashed, open circles at \(b = 0.05, 0.10\)) and the
Poisson overlap upper bound \(1 - \ee^{-s_b}\) of \eqref{eq:finite-gap} (solid, filled
circles), with the zero-fixed-point single-atom lower witness
\(\tfrac{1}{2}(\ee^{-1} - \ee^{-\theta(b)})\) shown dotted.}
\label{fig:regimes-gap}
\end{figure}

Figure~\ref{fig:regimes-gap} summarizes both regimes in the scaling-exponent plane at
fixed \(g = 1\) alongside the quantitative bounds on \(D_b\).

\subsection{Prior work}
\label{subsec:prior}

Feynman's permutation representation~\cite{Feynman1953} motivated two large bodies of
mathematical work. On the ideal-gas and spatial-permutation side,
S\"ut\H{o}~\cite{Suto1993,Suto2002} proved that macroscopic exchange cycles appear
above the critical density for Bose--Einstein condensation and carry the condensate
fraction (with a unified Feynman--Kac derivation of off-diagonal long-range order and
\(\PD(1)\) long-loop limits for the continuum ideal Bose gas given recently by
K\"onig, Vogel, and Zass~\cite{KonigVogelZass2025}). For spatial random permutations
with suitable cycle weights, Betz and Ueltschi~\cite{BetzUeltschi2011} established
Poisson--Dirichlet statistics for the macroscopic cycle lengths, obtaining \(\PD(1)\)
in the asymptotically unweighted case after normalization by the macroscopic mass, and
Elboim and Peled~\cite{ElboimPeled2019} subsequently determined cycle-length
distributions across the subcritical, critical, and supercritical regimes of Euclidean
random permutations (see also
\cite{Kingman1975,ArratiaBarbourTavare2003,ChevallierKrauth2007,BetzUeltschi2009,GrosskinskyLovisoloUeltschi2012,ErcolaniUeltschi2014};
for split-merge characterizations of \(\PD(1)\), see~\cite{DiaconisMayerWolfZeitouniZerner2004}
for uniqueness of the invariant measure, \cite{Schramm2005} for compositions of random
transpositions, and \cite{IoffeToth2020} for stationary random stirring on a lattice
torus). On the interacting Bose-gas side, rigorous results have focused mainly on
Bose--Einstein condensation, off-diagonal long-range order, and superfluid stiffness in
the Gross--Pitaevskii and dilute continuum or lattice limits
\cite{PenroseOnsager1956,Yang1962,DysonLiebSimon1978,LiebSeiringer2002,LiebSeiringerYngvason2002,LiebSeiringerSolovejYngvason2005,AizenmanLiebSeiringerSolovejYngvason2004,Sankovich2013,Sankovich2018}.
On exchange cycles in interacting models, Boland and Pul\'e~\cite{BolandPule2008}
computed the long-cycle density for the infinite-range-hopping hard-core
Bose--Hubbard model and showed that it can differ from the condensate density, while
Quitmann and Taggi~\cite{QuitmannTaggi2023} proved the existence of macroscopic loops
in a class of interacting random-loop models in dimensions \(d \ge 3\), including a
modified grand-canonical discrete-space Bose gas with single-step trajectories.
In parallel, quantum Monte Carlo simulations have investigated exchange cycles and
winding numbers across Bose--Hubbard and continuum phase diagrams
\cite{PollockCeperley1987,Ceperley1995,ProkofevSvistunovTupitsyn1998,HolzmannKrauth1999,CapogrossoSansoneProkofevSvistunov2007,ShpaniLinguaWangCapogrossoSansone2020}.

By contrast, Theorems~\ref{thm:diffusive-tv}--\ref{thm:mesoscopic} directly control the
canonical named permutation marginal \(p_g \in \mathcal{P}(S_N)\) of the microscopic
nearest-neighbor soft-core Bose--Hubbard Hamiltonian~\eqref{eq:hamiltonian} in three
dimensions, without infinite-range hopping, single-step trajectory modifications,
cycle factorization, or Markovian split-merge assumptions. Two features deserve emphasis. First, in the diffusive regime, comparing the
entire \(N\)-particle law in total variation against \(p_0\) goes far beyond weak
convergence of ranked cycle fractions: it captures simultaneously all finite-length
cycle counts and detects the exact finite-\(b\) gap \(D_b \in (0,1)\) separating the
canonical Bose gas from uniform permutations. Second, in the mesoscopic dilute window
below diffusion time, where full-group total variation to \(p_0\) is not available,
replacing global symmetrization by an auxiliary random selection of worldline segments
grouped by starting position on the healing-length scale and a determinantal hitting
inequality driven by uniform three-dimensional torus resistance still yields uniform
fixed-\(k\) deletion to \(U_k\) and hence \(\PD(1)\) for all macroscopic cycles.

\subsection{Proof overview}
\label{subsec:org}

Section~\ref{sec:microscopic} establishes the basic finite-volume identities:
positivity, centrality, the symmetric-sector trace formula, ideal-gas cycle
factorization, the fixed-box \(T = 0\) limit, and the quantitative finite-box pair
bound (Proposition~\ref{prop:two-names}). Section~\ref{sec:diffusive} proves uniform
comparison of prescribed closed cycles across all diffusive temperatures by combining
zero-mode projection estimates, two-sided thermal tangent inequalities, and
swap-defect contraction. Section~\ref{sec:lifting} develops the two-path second-moment
smoothing bound on aligned switches and lifts short-cycle convergence to full-group
total variation, proving Theorems~\ref{thm:diffusive-tv}, \ref{thm:joint-gap}, and
\ref{thm:thermal-diffusion}. Section~\ref{sec:mesoscopic} constructs the two-wing
disintegration, exponential local tails, and alternating inclusion--exclusion selection
law in the mesoscopic window, producing two-sided within-cell swap symmetry.
Section~\ref{sec:routing} proves the averaged-row determinantal bound for missed
cycles, pairs it with the uniform three-dimensional torus resistance bound, recovers
unselected excursions, and closes bounded aspect ratios to prove the fixed-subset parts
of Theorem~\ref{thm:mesoscopic}. Section~\ref{sec:empirical} derives the exact
empirical cycle-share variance identity and rearrangement distance inequality that
convert fixed-subset uniformity into \(P_2 \to 1/2\) and \(\PD(1)\) convergence
without requiring short-cycle limits, completing Theorems~\ref{thm:diffusive-tv} and
\ref{thm:mesoscopic}, and Section~\ref{sec:discussion} discusses physical implications
and open problems. The standalone Lean~4.36.0 formalization is publicly available on
GitHub (\url{https://github.com/takkyu2/dilute-bh-permutation-lean}) and archived on
Zenodo (\url{https://doi.org/10.5281/zenodo.25696055}); Appendix~\ref{app:verification}
documents the theorem correspondence and local dual-kernel verification.

\section{Exact Finite-Box Structure}
\label{sec:microscopic}

We begin by recording the exact finite-volume identities linking the ordered-configuration
heat trace \eqref{eq:named-law} to the bosonic symmetric sector, the ideal-gas cycle
product, the fixed-box zero-temperature limit, and the quantitative finite-box pair
bound.

\subsection{Symmetric-sector trace}
\label{subsec:sym-trace}

Let \(\mathrm{Sym}^N(\Lambda)\) denote the set of multisets of \(N\) sites in
\(\Lambda\) (allowing repetitions). For each ordered configuration \(X \in \Lambda^N\),
write \([X] \in \mathrm{Sym}^N(\Lambda)\) for its underlying multiset of occupied
sites, and let \(c([X]) = \abs{\{Y \in \Lambda^N : [Y] = [X]\}}\) be the size of its
\(S_N\)-orbit. Define the real matrix \(B\) with rows indexed by \(\Lambda^N\) and
columns indexed by \(\mathrm{Sym}^N(\Lambda)\) via
\begin{equation}
\label{eq:sym-basis}
B_{X, m} = \begin{cases}
  c(m)^{-1/2}, & [X] = m,\\
  0, & [X] \neq m.
\end{cases}
\end{equation}
The columns of \(B\) are the normalized orbit sums spanning the fully symmetric
\(N\)-particle bosonic Hilbert space, so \(P = B B^\top\) is the orthogonal projection
onto symmetric states.

\begin{proposition}[Finite-volume microscopic identities]
\label{prop:micro}
Let \(L, N \in \Nat\) (side length \(\ell = L + 3\)).
\begin{enumerate}
\item Symmetric-sector trace: for all \(g, \beta \in \R\),
\begin{equation}
\label{eq:canonical-trace}
B^\top B = I,
\qquad
\sum_{\pi \in S_N} M_g(\pi)
  = N!\,\Tr\exp\!\bigl(-\beta B^\top H_{L,N}(g) B\bigr).
\end{equation}
\item Positivity, normalization, and centrality: for all \(g \ge 0\) and \(\beta > 0\),
\(Z_{\mathrm{tot}} > 0\), \(p_g(\pi) \ge 0\) for all \(\pi \in S_N\),
\(\sum_{\pi \in S_N} p_g(\pi) = 1\), and \(p_g(\sigma \pi \sigma^{-1}) = p_g(\pi)\)
for all \(\pi, \sigma \in S_N\).
\item Uniqueness of induced permutations: for every injection
\(e : \{1,\dots,k\} \hookrightarrow \{1,\dots,N\}\) and every \(\pi \in S_N\), there
exists a unique permutation \(\sigma = \pi|_e \in S_k\) such that for each
\(i \in \{1,\dots,k\}\), \(e(\sigma(i))\) is the first return of \(\pi^n(e(i))\)
(\(n \ge 1\)) to \(\mathrm{range}(e)\).
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
For (1), distinct columns of \(B\) have disjoint supports and unit Euclidean norm, so
\(B^\top B = I\). Because \(H_{L,N}(g)\) commutes with all particle relabeling
operators \(U_\pi\) defined by \((U_\pi \psi)(X) = \psi(X \circ \pi)\), the symmetric
projection satisfies \(P = (N!)^{-1} \sum_{\pi \in S_N} U_\pi = B B^\top\). Hence
\[
\sum_{\pi \in S_N} M_g(\pi)
  = \sum_{\pi \in S_N} \Tr\bigl(U_\pi \ee^{-\beta H_{L,N}(g)}\bigr)
  = N!\,\Tr\bigl(B B^\top \ee^{-\beta H_{L,N}(g)}\bigr)
  = N!\,\Tr\exp\!\bigl(-\beta B^\top H_{L,N}(g) B\bigr),
\]
using cyclicity of the trace and the intertwining identity
\(B^\top \ee^{-\beta H} B = \ee^{-\beta B^\top H B}\) on the invariant symmetric
subspace.

For (2), because \(B^\top H_{L,N}(g) B\) is real symmetric, its exponential is strictly
positive definite and has strictly positive trace, giving \(Z_{\mathrm{tot}} > 0\).
For \(g \ge 0\) and \(\beta > 0\), the matrix \(-\beta H_{L,N}(g)\) has nonnegative
off-diagonal entries, so shifting by a sufficiently large multiple of the identity
shows that every matrix element \([\ee^{-\beta H_{L,N}(g)}]_{X,Y}\) is nonnegative;
summing over \(X\) yields \(M_g(\pi) \ge 0\). Conjugacy invariance follows from
relabeling the summation variable \(X \mapsto X \circ \sigma\) together with the
invariance \([\ee^{-\beta H}]_{X \circ \sigma,\, Y \circ \sigma} = [\ee^{-\beta H}]_{X,Y}\).

For (3), because \(\pi\) is a bijection on the finite set \(\{1,\dots,N\}\), every
element \(e(i)\) returns to itself in a positive number of steps, so the set of
positive return times to \(\mathrm{range}(e)\) is nonempty and has a least element
\(n_i \ge 1\). Setting \(\sigma(i) = e^{-1}(\pi^{n_i}(e(i)))\) defines an injective
map on \(\{1,\dots,k\}\) (if \(\sigma(i) = \sigma(j)\) with \(n_i \le n_j\), then
\(\pi^{n_j - n_i}(e(j)) = e(i) \in \mathrm{range}(e)\) forces \(n_j = n_i\) and hence
\(i = j\)), therefore a permutation in \(S_k\), uniquely determined by the first-return
condition.
\end{proof}

\subsection{Ideal-gas cycle factorization}
\label{subsec:ideal-cycles}

At \(g = 0\), the Hamiltonian \(H_{L,N}(0) = \sum_{i=1}^N (-\Delta_i)\) splits into
\(N\) commuting single-particle Laplacians, so the heat kernel factorizes over
particles:
\([\ee^{-\beta H_{L,N}(0)}]_{X,Y} = \prod_{i=1}^N K_\beta(X_i, Y_i)\), where
\(K_\beta = \ee^{\beta \Delta}\) is the single-particle continuous-time random-walk
heat kernel on \(\Lambda\). On the periodic cubic torus \(\Lambda = (\Z/\ell\Z)^3\),
the eigenvalues of \(-\Delta\) are
\begin{equation}
\label{eq:dispersion}
\varepsilon_\ell(p) = \sum_{a=1}^3 \Bigl(2 - 2\cos\frac{2\pi p_a}{\ell}\Bigr),
\qquad p = (p_1, p_2, p_3) \in (\Z/\ell\Z)^3,
\end{equation}
with complex Fourier eigenfunctions
\(\phi_p(x) = V^{-1/2}\prod_{a=1}^3 \exp(2\pi \mathrm{i}\, p_a x_a / \ell)\). Taking
\(\sqrt{2}\,\mathrm{Re}\,\phi_p\) and \(\sqrt{2}\,\mathrm{Im}\,\phi_p\) for one
representative of each non-self-inverse pair \(\{p, -p\}\), together with the real
characters \(\phi_p\) at self-inverse momenta \(2p \equiv 0 \pmod{\ell}\), produces a
real orthonormal eigenbasis.

\begin{proposition}[Ideal-gas cycle factorization]
\label{prop:ideal-cycles}
For every \(L, N \in \Nat\), \(\beta > 0\), and \(\pi \in S_N\),
\begin{equation}
\label{eq:ideal-cycles}
M_0(\pi) = \prod_{j \in \mathrm{profile}(\pi)}
  \sum_{p \in (\Z/\ell\Z)^3} \exp\!\bigl(-j \beta\,\varepsilon_\ell(p)\bigr),
\end{equation}
where the product runs over all cycles of \(\pi\), including fixed points (\(j = 1\)).
\end{proposition}

\begin{proof}[Proof outline]
Decomposing \(\{1,\dots,N\}\) into disjoint cycles \(C\) of \(\pi\), the sum over
\(X \in \Lambda^N\) factors across cycles into
\(\prod_C \sum_{(x_1,\dots,x_{\abs{C}}) \in \Lambda^{\abs{C}}} \prod_{r=1}^{\abs{C}} K_\beta(x_r, x_{r+1})
 = \prod_C \Tr(K_\beta^{\abs{C}}) = \prod_C \Tr(\ee^{\abs{C}\beta \Delta})\).
Evaluating the single-particle trace in the Fourier basis of \eqref{eq:dispersion}
yields \eqref{eq:ideal-cycles}.
\end{proof}

\subsection{Fixed-volume zero-temperature limit}
\label{subsec:zero-temp}

Because the microscopic configuration graph on \(\Lambda^N\) is connected and
\(-H_{L,N}(g)\) has nonnegative off-diagonal entries, the Perron--Frobenius theorem
guarantees a unique strictly positive ground state on the symmetric sector (and indeed
on the full configuration space \(\R^{\Lambda^N}\)). A direct spectral-gap expansion
of \(M_g(\pi)\) as \(\beta \to \infty\) then shows that all permutations carry the
same asymptotic weight, since the unique ground state is totally symmetric under
particle relabeling.

\begin{proposition}[Fixed-box zero-temperature limit]
\label{prop:zero-temp}
For every \(L, N \in \Nat\) and \(g \ge 0\),
\begin{equation}
\label{eq:zero-temp}
\lim_{\beta \to \infty} p_g(\pi) = \frac{1}{N!}
\qquad (\forall \pi \in S_N),
\end{equation}
and consequently \(p_g^{(0)} = U_N\).
\end{proposition}

In fact, the formal proof establishes a stronger uniform cooling bound for bounded
particle number \(N \le M\) and bounded coupling \(0 \le g \le D\): for any fixed
\(k \in \Nat\) and \(\varepsilon > 0\), there exists \(j \in \Nat\) depending only on
\((D, M, k, \varepsilon)\) (and independent of the side length \(\ell\)) such that
\(\beta > j \ell^2\) already forces
\(\dtv(\mathcal{L}_{p_g}(\Pi|_e), U_k) < \varepsilon\) for all injections \(e\).
This \(\ell\)-uniform cooling bound is achieved by iterating a swap-defect contraction
(Section~\ref{subsec:cold-contraction}) across \(j\) diffusive time intervals using
a uniform heat-kernel minorant on small boxes, and plays a decisive role when closing
the bounded-aspect-ratio branch of Theorem~\ref{thm:mesoscopic} in
Section~\ref{subsec:narrow}.

\subsection{Explicit finite-box pair bound}
\label{subsec:two-names}

Before turning to asymptotic regimes, we sketch the direct finite-box proof of
Proposition~\ref{prop:two-names}, which uses no density cap and no large-\(N\)
assumption.

Fix \(\ell \ge 16\), \(g \ge 0\), \(\beta \ge \ell^2\), and distinct labels
\(i \neq j\). Let \(s = (i\thinspace j) \in S_N\) be the transposition swapping \(i\)
and \(j\). A basic combinatorial property of cycles is that whenever \(i\) and \(j\)
lie in distinct cycles of \(\pi\), right multiplication by \(s\) merges those two
cycles into a single cycle of \(\pi s\); conversely, if \(i\) and \(j\) lie in the
same cycle of \(\pi\), then \(\pi s\) splits that cycle into two cycles separating
\(i\) and \(j\).

Set \(u = \ell^2 / 2\) so that \(2u \le \beta\), choose a sufficiently fine uniform
time step \(\Delta t = u / n\) with \(0 < \Delta t \le 1/16\) (so \(n \Delta t = u\)
with \(n\) steps in each half-diffusive block), and approximate \([0, \beta]\) by
\(\lfloor \beta / \Delta t \rfloor\) uniform steps (leaving an endpoint time
discrepancy of at most \(u / n\)). By the Lie--Trotter product formula, the resulting
discrete-time path-integral approximation \(M_n(\pi)\) converges to \(M_g(\pi)\) as
\(n \to \infty\). On the first two blocks of total length \(2u = \ell^2\), let
\(K_n(X, Y)\) be the two-block interacting transfer matrix. For \(\ell \ge 16\), the
three-dimensional free heat kernel satisfies
\(K_{\ell^2}(x, z) \le 1.008\, K_{\ell^2}(x, y)\) for all \(x, y, z \in \Lambda\), so
swapping the destinations \((y_i, y_j)\) changes the bare free bridge product weight by
at most \(1.008^2 \le \ee^{0.02}\).

Conditioned on the exterior trajectories of particles other than \(i, j\) and on the
endpoints \((X, Y)\), replacing the \((i, j)\) trajectories by independent free bridges
between \((x_i, y_j)\) and \((x_j, y_i)\) increases the expected total pairwise contact
cost by at most an explicit mutual-contact allowance \(m = 2.02 g\) (using the discrete
Green-function bound valid for \(\Delta t \le 1/16\)) plus a nonnegative contact
majorant \(f(w)\) formed as the sum of two single-bridge contact functionals summed
over all particle labels (which upper-bounds the exterior-contact cost). Combining the
scalar tangent inequality
\(1 + (r - d) - (m + f) \le \ee^{r - d} \ee^{-(m + f)}\) (with \(d = 0.02\)) with
Jensen's inequality on the two free bridges and the bare-weight factor \(\ee^{0.02}\)
gives, for every configuration pair \((X, Y)\) and every \(r \in \R\), the pointwise
matrix bound
\[
(1 + r - 0.02 - 2.02 g)\, K_n(X, Y)
  \le \ee^r \min\!\bigl(K_n(X, Y),\, K_n(X, Y \circ s)\bigr) + \mu_n(f; X, Y),
\]
where \(\mu_n(f)\) is the \(f\)-weighted discrete two-block path measure. Multiplying
by the remaining propagator, summing over all permutations \(\pi \in S_N\), and
applying the exact all-permutation overlap inequality
\(\sum_{\pi \in S_N} \min(M_n(\pi), M_n(\pi s)) \le 2 \sum_{\pi\text{ joins }i,j} M_n(\pi)\)
(valid because every pair \(\{\pi, \pi s\}\) contains one permutation joining \(i, j\)
and one separating them) introduces the factor \(2 \ee^r P_2(i, j)\). Averaging the
exterior-contact contribution \(\mu_n(f)\) over all distinct pairs \((i, j)\) by
conjugacy invariance bounds it in terms of the canonical equilibrium density and the
integrated three-dimensional discrete Green sum across the two blocks, controlled
explicitly by \(g\) and \(A = g N / \ell\). Passing to the continuous-time limit
\(n \to \infty\) at fixed \((\ell, N, g, \beta)\) yields for every \(r \in \R\) the
exact inequality
\begin{equation}
\label{eq:continuous-join}
N(1 + r - 0.02 - 2.02 g)
  \le 2 N \ee^r P_2(i, j)
    + 4.04 g N \left(1 + \frac{3 N}{4 \ell}(A + 1.006)\right).
\end{equation}
Because \(g N / \ell = A\) and
\(4.04 g + 3.03 A(A + 1.006) \le 3(2.1 g + 1.5 A(1 + A)) - 2.02 g\) for all
\(g, A \ge 0\), setting \(r = 0.02 + 3(2.1 g + 1.5 A(1 + A))\) cancels the last term
in \eqref{eq:continuous-join} against \(N(r - 0.02 - 2.02 g)\) and divides by \(N > 0\)
to yield \(1 \le 2 \ee^r P_2(i, j)\), which is \eqref{eq:two-names}.

\section{Prescribed Closed Cycles at Diffusive Times}
\label{sec:diffusive}

To compare the full interacting permutation law against the ideal gas at and beyond box
diffusion time, we first control the probability that a prescribed list of \(k\) named
particles forms closed cycles according to a fixed permutation \(\sigma \in S_k\).
For an injection \(e : \{1,\dots,k\} \hookrightarrow \{1,\dots,N\}\) and
\(\sigma \in S_k\), let
\[
E_{e,\sigma} = \bigl\{\pi \in S_N : \pi(e(i)) = e(\sigma(i))\text{ for all }i = 1,\dots,k\bigr\}
\]
be the closed-cycle event, requiring that no untagged particle enter any cycle passing
through \(\mathrm{range}(e)\). Writing \((N)_k = N!/(N-k)!\) for the falling factorial
and fixing any \(\sigma \in S_k\), the shifted-event functional
\(F(\tau) = (N)_k\, \Pr(\pi \tau \in E_{e,\sigma})\) (\(\tau \in S_N\)) depends only
on the \(k\) images \(\tau(e(1)),\dots,\tau(e(k))\) and has exact full-group average
\((N!)^{-1}\sum_{\tau \in S_N} F(\tau) = 1\) for every probability law on \(S_N\)
whenever \(k \le N\).

\subsection{Zero-mode projection}
\label{subsec:zero-mode}

Fix \(k \in \Nat\) and a parameter \(D \ge 4096\), and consider a finite box obeying
\begin{equation}
\label{eq:bounded-ratio}
\ell \ge 2 D^4,
\qquad
0 \le g \le D,
\qquad
\frac{g N}{\ell} \le D,
\qquad
\frac{\ell^2}{D} \le \beta \le D \ell^2.
\end{equation}
Let \(P\) denote the orthogonal projection onto fully symmetric states in
\(\R^{\Lambda^N}\), let \(P_b\) be symmetrization over the \(N - k\) untagged
(bath) coordinates alone, and let \(Q\) be the orthogonal projection placing all \(k\)
tagged coordinates in the spatially constant zero-momentum orbital while keeping the
bath symmetric. Write \(H = H_{L,N}(g)\), \(T = \ee^{-\beta H} P_b\), and
\(Z = \Tr(\ee^{-\beta H} P)\). Summing over all permutations of the bath labels gives
the exact trace identity
\begin{equation}
\label{eq:specified-trace}
(N)_k\, \Pr_g(E_{e,\sigma}) = Z^{-1} \Tr\bigl(U_\sigma T\bigr),
\end{equation}
where \(U_\sigma\) permutes only the \(k\) tagged coordinates according to \(\sigma\)
(compare the single-cycle bath-symmetrized trace representation of~\cite{BolandPule2008}).

\begin{lemma}[Orbit-by-orbit projection bound]
\label{lem:proj-diff}
Let \(J\) be the total excited-mode number operator on \(\R^{\Lambda^N}\) (counting
nonzero momentum occupations across all \(N\) particles, including the \(k\) tagged
particles). For every vector \(v \in \R^{\Lambda^N}\) satisfying \(P_b v = v\),
\begin{equation}
\label{eq:proj-diff}
N \norm{(P - Q) v}^2 \le k \langle v, J v \rangle.
\end{equation}
\end{lemma}

\begin{proof}[Proof outline]
Work in an orthonormal single-particle real basis whose first element is the constant
mode \(\phi_0(x) = V^{-1/2}\), inducing an orthonormal product basis indexed by
mode-tuples \(X\). For any \(X\) and any \(Y\) in the same \(S_N\)-orbit as \(X\),
let \(q_X \in \{0,1\}\) be the indicator that all \(k\) tagged coordinates of \(X\)
occupy the zero mode. Whenever \(q_X = q_Y = 1\), the remaining \(N - k\) bath modes
have identical multiplicities in \(X\) and \(Y\), so \(P_b v = v\) forces \(v_X = v_Y\).
Consequently, for every pair \((X, Y)\) in the same orbit, symmetrizing the algebraic
expression \(v_X v_Y - 2 q_X v_X v_Y + q_X v_X^2 - (1 - q_Y) v_X^2\) in \((X, Y)\)
produces a nonpositive quantity: it vanishes identically when \(q_X = q_Y = 1\) (since
\(v_X = v_Y\)), equals \(-(v_X - v_Y)^2 \le 0\) when \(q_X = q_Y = 0\), and vanishes
identically by exact cancellation when \(q_X \neq q_Y\) (for \(q_X = 1, q_Y = 0\), the
two ordered terms are \(-v_X v_Y\) and \(+v_X v_Y\)). Averaging \(Y\) uniformly over the
\(S_N\)-orbit of \(X\) and summing over \(X\) identifies the first three terms with
\(\norm{(P - Q) v}^2\) and bounds the orbit average of \(1 - q_Y\) by
\(k J(X) / N\) via a union bound over the \(k\) tagged coordinates, giving \eqref{eq:proj-diff}.
\end{proof}

Introduce the trace pairing \(\langle A, B \rangle_T = Z^{-1} \Tr(T A^\dagger B)\) and
seminorm \(\norm{A}_T^2 = \langle A, A \rangle_T\). Any uniformly bounded
multiplication operator \(M\) acting solely on the \(k\) tagged positions commutes with
all bath excitation projections and changes the total excitation count \(J\) by at most
\(k\). Combining Lemma~\ref{lem:proj-diff} with a finite-temperature Jastrow
variational energy and depletion estimate (showing \(Z^{-1} \Tr(T J) = o(N)\) uniformly
in \eqref{eq:bounded-ratio} as \(N \to \infty\)) yields \(\norm{(P - Q) M}_T \to 0\)
uniformly over bounded tag multipliers \(M\).

\subsection{Thermal tangent bounds}
\label{subsec:tangent}

Let \(f : \Lambda^k \to \R\) be a real eigenfunction of the free \(k\)-particle
Laplacian \(H_k(0) = \sum_{i=1}^k (-\Delta_i)\) with eigenvalue \(\mu \ge 0\),
normalized in the uniform spatial mean-square norm
\(\overline{f^2} = V^{-k} \sum_{x \in \Lambda^k} f(x)^2 = 1\) (or a difference
\(f - h\) of two such eigenfunctions in the same eigenspace, obeying
\(\overline{(f - h)^2} \le 4\)), and let
\(M = M_f\) be multiplication by \(f\) on the \(k\) tagged coordinates. Set
\(B = \beta([H, M] - \mu M)\), \(W = M P\), and \(w = \ee^{-\beta \mu}\). Because
the on-site repulsion commutes with \(M\), the commutator \([H, M]\) involves only
single-particle hops of the \(k\) tagged particles:
\[
(B v)(X) = -\beta \sum_{Y} \bigl(f(X) - f(Y)\bigr)\bigl(v(X) - v(Y)\bigr),
\]
summed over single nearest-neighbor moves of the tagged coordinates. Crucially,
\(B Q = 0\) identically, because any vector in the range of \(Q\) is constant in all
tagged coordinates.

Spectral diagonalization of the real symmetric Hamiltonian \(H\) together with the
scalar tangent inequality \(1 + x \le \ee^x\) applied to each pair of spectral levels
produces a two-sided thermal tangent inequality:
\begin{equation}
\label{eq:thermal-tangent}
w \norm{W}_T^2 - w \langle W, B P \rangle_T
  \le \norm{W^\dagger}_T^2
  \le w \norm{W}_T^2 - \langle (B P)^\dagger, W^\dagger \rangle_T.
\end{equation}
Using \(B Q = 0\), the two error inner products rewrite as
\(\langle B^\dagger M P, P - Q \rangle_T\) and
\(\langle B^\dagger, (P - Q) M \rangle_T\). On any fixed energy window
\(\beta \mu \le R\), the mean-square normalization controls \(f\) and its discrete
gradient uniformly with constants depending only on \((k, D, R)\), so edgewise
Cauchy--Schwarz bounds \(\norm{B^\dagger}_T^2 + \norm{B^\dagger M}_T^2\) by a constant
(depending on \(k, D, R\)) times \(Z^{-1} \Tr(T(1 + \beta K_{\mathrm{tag}}))\), where
\(K_{\mathrm{tag}}\) is the kinetic energy of the \(k\) tagged particles. Because
\(P\) commutes with \(T\), right multiplication by \(P\) does not increase the
\(T\)-norm; hence both error terms in \eqref{eq:thermal-tangent} vanish uniformly as
\(N \to \infty\).

Using \(Q M^2 Q = \overline{f^2}\, Q\) and replacing \(P\) by \(Q\) once more gives
\(\norm{Q M}_T^2 = \ee^{-\beta \mu} \overline{f^2} + o(1)\) uniformly for
\(\beta \mu \le R\) (with \(\overline{f^2} = 1\) for normalized eigenfunctions and
\(\overline{(f - h)^2} \le 4\) for differences). Polarizing with \(f, h, f - h\) inside
each free eigenspace and taking \(h = f \circ \sigma\) reconstructs the low-energy contribution to
\(Z^{-1} \Tr(U_\sigma T)\) against the corresponding low-energy sum of the free
\(k\)-particle trace \(M_0(\sigma)\). Meanwhile, the high-energy tail
\(\beta \mu > R\) is bounded by \(R^{-1}\) times a constant (depending only on \(k\)
and \(D\)) via the scaled tag kinetic energy and the free half-time trace. Choosing
\(R\) first from \(\varepsilon\) and then taking \(N \ge n_0(k, D, \varepsilon)\)
yields the bounded-ratio closed-cycle theorem.

\begin{proposition}[Closed cycles at bounded diffusion ratios]
\label{prop:closed-limit}
For every \(k \in \Nat\), \(D \ge 4096\), and \(\varepsilon > 0\), there exists
\(n_0 \in \Nat\) such that whenever \((\ell, N, g, \beta)\) satisfies
\eqref{eq:bounded-ratio} and \(N \ge n_0\), every injection
\(e : \{1,\dots,k\} \hookrightarrow \{1,\dots,N\}\) and every \(\sigma \in S_k\)
satisfy
\begin{equation}
\label{eq:closed-limit}
\left\lvert
  (N)_k\, \Pr_g(E_{e,\sigma})
  - M_0^{(k)}(\sigma)
\right\rvert \le \varepsilon,
\end{equation}
where \(M_0^{(k)}(\sigma) = \Tr(U_\sigma \ee^{-\beta H_k(0)})\) is the unnormalized
free twisted trace on \(k\) particles.
\end{proposition}

Notice that Proposition~\ref{prop:closed-limit} requires no density upper bound
\(\rho \le 2\), but it does assume the upper bound \(\beta \le D \ell^2\).

\subsection{Deep-diffusive contraction}
\label{subsec:cold-contraction}

To remove the upper bound \(\beta \le D \ell^2\), we exploit exponential contraction
of transposition asymmetries across repeated diffusive time blocks. For \(q \in [0,1]\)
and real \(x, y \ge 0\), define the relative swap defect
\begin{equation}
\label{eq:swap-defect}
S(x, y; q) = \bigl(\abs{x - y} - q(x + y)\bigr)_+,
\end{equation}
and for a transposition \(s \in S_N\) and entrywise nonnegative kernel \(A\) on
\(\Lambda^N \times \Lambda^N\), set
\(D_q(A)(X, Y) = S(A(X, Y), A(X, Y \circ s); q)\). Whenever a nonnegative kernel \(B\)
is invariant under simultaneous relabeling of both arguments, pairing intermediate
states \(Y\) and \(Y \circ s\) in \((AB)(X, Z) - (AB)(X, Z \circ s)\) yields the
entrywise submultiplicative contraction inequality
\begin{equation}
\label{eq:defect-concat}
D_{q r}(A B) \le D_q(A) B + A D_r(B)
\qquad (0 \le q, r \le 1).
\end{equation}

On a single block \(K\) of duration \(\ell^2 / (2 D)\), the two-path resampling bound
developed in Section~\ref{subsec:smoothing} below supplies constants \(R = R(D, m) \ge 1\)
and a nonnegative excess insertion \(B_{\mathrm{ex}}\) such that
\(K(X, Y \circ s) \le R K(X, Y) + B_{\mathrm{ex}}(X, Y \circ s)\), which implies
\(D_q(K)(X, Y) \le B_{\mathrm{ex}}(X, Y) + B_{\mathrm{ex}}(X, Y \circ s)\) with
strictly contractive factor \(q = 1 - 1/R < 1\). Iterating \eqref{eq:defect-concat}
over \(j\) disjoint blocks of duration \(\ell^2 / (2 D)\) inside \([0, \beta]\),
summing over all \(\pi \in S_N\) to absorb the transposition into the trace, and taking
the continuous-time mesh limit gives, for every \(\ell \ge 2 D^4\), \(0 \le g \le D\),
\(g N \le D \ell\), \(\beta \ge \ell^2 / D\) with \(\beta \ge j \ell^2 / (2 D)\), and
every transposition \(s \in S_N\),
\begin{equation}
\label{eq:cool-bound}
\sum_{\pi \in S_N} S\bigl(p_g(\pi),\, p_g(\pi s);\, q^j\bigr)
  \le 2 j\, C_{\mathrm{loss}}(D)\, \ell^{-m}.
\end{equation}

Fix \(\sigma \in S_k\) and form the shifted-event functional
\(F(\tau) = (N)_k \Pr_g(\pi \tau \in E_{e,\sigma})\) on \(S_N\), writing
\(M = \max_{\tau \in S_N} F(\tau)\). For any transposition \(s \in S_N\), summing
\eqref{eq:cool-bound} over permutations with \(\pi \tau \in E_{e,\sigma}\) shows that
\(\abs{F(\tau) - F(s \tau)} \le 2 q^j M + 2 j C_{\mathrm{loss}}(D) (N)_k \ell^{-m}\).
Given any two permutations \(\tau, \tau' \in S_N\), matching the \(k\) images
\(\tau(e(i))\) to \(\tau'(e(i))\) one coordinate at a time produces a permutation
\(\upsilon \in S_N\) reachable from \(\tau\) in at most \(k\) left transpositions
such that \(\upsilon(e(i)) = \tau'(e(i))\) for every \(i = 1,\dots,k\), hence
\(F(\upsilon) = F(\tau')\). Setting \(a = 2 k q^j\) and
\(d = 2 k j C_{\mathrm{loss}}(D) (N)_k \ell^{-m}\), this yields the diameter bound
\(\abs{F(\tau) - F(\tau')} \le a M + d\) for all \(\tau, \tau' \in S_N\). Because the
full-group average of \(F\) over \(S_N\) equals \(1\) identically, we obtain both
\(M - 1 \le a M + d\) and \(\abs{F(\mathrm{id}) - 1} \le a M + d\); whenever \(a < 1\),
it follows that \(M \le (1 + d)/(1 - a)\) and
\(\abs{(N)_k \Pr_g(E_{e,\sigma}) - 1} \le (a + d)/(1 - a)\). Choosing \(m = 3k + 1\),
selecting \(j\) large enough that \(a = 2 k q^j\) is small, and using \(\rho \le 2\)
(so \((N)_k \le (2 \ell^3)^k\) makes \(\ell^{-m} (N)_k = O(\ell^{-1})\)) forces
\(\abs{(N)_k \Pr_g(E_{e,\sigma}) - 1} \le \varepsilon / 2\) uniformly for all
\(\beta \ge j \ell^2\) and sufficiently large \(\ell\). Applying the same bound to
\(g = 0\) and invoking Proposition~\ref{prop:closed-limit} with enlarged parameter
\(U = \max(D, j)\) on the complementary range \(\ell^2 / D \le \beta \le j \ell^2\)
yields uniform closed-cycle comparison over all diffusive temperatures.

\begin{theorem}[Uniform closed-cycle comparison]
\label{thm:uniform-short}
For every \(k \in \Nat\), \(D \ge 4096\), and \(\varepsilon > 0\), there exist
\(B_0 > 0\) and \(n_0 \in \Nat\) such that whenever \(\ell \ge B_0\), \(N \ge n_0\),
\(0 \le g \le D\), \(g N \le D \ell\), \(\rho \le 2\), and \(\beta \ge \ell^2 / D\),
every injection \(e : \{1,\dots,k\} \hookrightarrow \{1,\dots,N\}\) and every
\(\sigma \in S_k\) satisfy
\begin{equation}
\label{eq:uniform-short}
(N)_k \bigl\lvert \Pr_g(E_{e,\sigma}) - \Pr_0(E_{e,\sigma}) \bigr\rvert \le \varepsilon.
\end{equation}
\end{theorem}

\section{Full-Group Total Variation at Diffusive Times}
\label{sec:lifting}

Theorem~\ref{thm:uniform-short} matches all finite-length cycle counts of \(p_g\) and
\(p_0\), but controlling the total variation distance on the entire symmetric group
\(S_N\) requires showing that the interacting and ideal densities vary smoothly when
long cycles merge or split. We achieve this through a two-path second-moment estimate
on aligned switches, followed by a deterministic partition-coalescence lifting lemma.

\subsection{Aligned-switch smoothing}
\label{subsec:smoothing}

Fix \(D \ge 4096\) and \(m \in \Nat\), and assume \(\ell \ge 2 D^4\), \(0 \le g \le D\),
\(g N \le D \ell\), and \(\beta \ge \ell^2 / D\) (no upper bound on \(\beta/\ell^2\)
or \(\rho\) is required at this stage). On a sufficiently fine admissible discrete-time
mesh approximating a diffusive block of length \(\ell^2 / (2 D)\) embedded inside
\([0, \beta]\), write \(\widetilde{P}_\pi(F)\) for the unnormalized discrete-time
path-integral trace at permutation \(\pi\) with path observable \(F\), and
\(P_\pi(F) = \widetilde{P}_\pi(F) / Z_{\mathrm{tot}}\) normalized by the exact
continuous-time total mass \(Z_{\mathrm{tot}}\) (so \(p_\pi = P_\pi(1) \to p_g(\pi)\)
as the mesh refines).

Let \(a(x, y, u)\) be an upper bound on the expected on-site contact cost accrued by a
free single-particle bridge from \(x\) to \(y\) against an external trajectory \(u\).
Using static exponential-moment bounds for the spatial maximum of the heat-kernel
convolution with the instantaneous particle configuration, on every sufficiently fine
admissible mesh one simultaneously controls both
\[
\sum_{i=1}^N a(x, y, w_i) \le K + B,
\qquad
\sum_{i=1}^N a(X_i, Y_i, u) \le K + B
\]
uniformly over all \((x, y, u)\), with a nonnegative relabeling-invariant excess
functional \(B\) satisfying
\(\sum_{\pi \in S_N} \widetilde{P}_\pi(B) \le C_{\mathrm{loss}}(D)\,\ell^{-m} Z_{\mathrm{tot}}\)
(that is, \(\sum_{\pi \in S_N} P_\pi(B) \le C_{\mathrm{loss}}(D)\,\ell^{-m}\)) and
\(K = K(D, m)\) independent of \((\ell, N, \beta)\) and the time mesh.

For any transposition \(j \in S_N\), integrate out only the two trajectories moved by
\(j\) conditioned on all other trajectories and on the endpoints \((X, Y)\) of \(j\),
letting \(z_j(X, Y)\) and \(z_j'(X, Y) = z_j(X, Y \circ j)\) denote the unswapped and
swapped conditional two-path partition functions (with volume normalization). Both are
bounded above by a constant, and on \(\{B \le 1\}\) the free-bridge lower bound and
Jensen's inequality give a uniform positive floor \(d > 0\) for both \(z_j\) and
\(z_j'\). Define the clipped swap ratio, discrepancy, and transported acceptance
function by
\begin{equation}
\label{eq:clipped-ratio}
r_j(X, Y) = \frac{z_j(X, Y \circ j)}{\max(d, z_j(X, Y))},
\qquad
Z_j = 1 - r_j,
\qquad
a_j(X, Y) = \frac{z_j(X, Y \circ j)}{\max(d, z_j(X, Y \circ j))}.
\end{equation}
Because \(r_j\) is bounded and depends only on the exterior trajectories and the
endpoints \((X, Y)\), swapping the two final endpoints on the right-hand side and
integrating against any observable \(F\) of the remaining \(N - 2\) trajectories gives
\(P_\pi(r_j F) = P_{\pi j}(a_j F)\). Since \(0 \le 1 - a_j \le B\) pointwise (on
\(\{B \le 1\}\) we have \(z_j(X, Y \circ j) \ge d\) and hence \(a_j = 1\)), this yields
\(P_\pi(Z_j) = p_\pi - p_{\pi j} + O(P_{\pi j}(B))\). Moreover, for any transposition
\(l\) disjoint from \(j\), deleting solely the on-site repulsion between the paths of
\(l\) and the paths of \(j\) produces a modified observable \(Z_l^{(-j)}\) independent
of \(j\)'s trajectories and swap, with \(\abs{Z_l - Z_l^{(-j)}}\) bounded by a constant
multiple of the bridge costs \(a\) between \(l\)'s endpoints and \(j\)'s two paths.

Now suppose \(J\) is a collection of \(s\) pairwise disjoint \emph{aligned switches}
joining two distinct cycles of \(\pi\): choose base elements \(u, v\) in two distinct
cycles and set \(j_r = (\pi^r(u)\,\pi^r(v))\) for \(r = 0,\dots,s-1\) (requiring \(s\)
not to exceed the shorter cycle length). Two elementary combinatorial facts hold for
every \(j, l \in J\):
\begin{enumerate}
\item every single switch \(\pi j\) merges the two cycles into one cycle of their
combined length, so all \(\pi j\) lie in the same conjugacy class;
\item every distinct pair \(\pi j l\) (\(j \neq l\)) merges and re-splits the two
cycles into the original pair of lengths, so \(\pi j l\) lies in the same conjugacy
class as \(\pi\).
\end{enumerate}
See Figure~\ref{fig:mechanisms}(a) for an illustration. Writing \(p, p'\) and \(b, b'\)
for the common central values of \(p_\sigma\) and \(P_\sigma(B)\) on the two classes,
replacing \(Z_l\) by \(Z_l^{(-j)}\) gives for every \(j \neq l\),
\[
P_\pi(Z_j Z_l) = P_\pi(Z_l) - P_{\pi j}(Z_l) + \text{error}
  = 2(p - p') + \text{error},
\]
where summing the interaction error over \(l \neq j\) uses the second bridge bound
\(\sum_l a(X_l, Y_l, u) \le K + B\) and stays \(O(p + p' + s(b + b'))\), without ever
removing all pairwise repulsions simultaneously. Since the diagonal terms are \(O(p)\),
nonnegativity of the quadratic form \(P_\pi((\sum_{j \in J} Z_j)^2) \ge 0\) yields
\(s(p' - p) \le A(p + p') + s A(b + b')\). Because the disjoint switches in \(J\)
commute pairwise, applying a first switch \(j \in J\) preserves the algebraic alignment
identity \((\pi j) j_r = \pi j_r j = j_{r+1} (\pi j)\) (and the same two conjugacy
classes), so reversing the roles of \(\pi\) and \(\pi j\) applies the identical
second-moment bound to produce the matching lower bound. Passing to the continuous-time
limit at fixed \((\ell, N)\) by finite-dimensional compactness of the nonnegative central
measure \(b_\pi\) produces the smoothing theorem.

\begin{proposition}[Long-cycle smoothing in the canonical law]
\label{prop:smoothing}
Fix \(D \ge 4096\) and \(m \in \Nat\). There exist constants \(A = A(D, m) \ge 1\)
and \(C_{\mathrm{loss}}(D) > 0\) such that whenever \(\ell \ge 2 D^4\),
\(0 \le g \le D\), \(g N \le D \ell\), and \(\beta \ge \ell^2 / D\), there exists a
nonnegative conjugacy-invariant function \(b : S_N \to \R_{\ge 0}\) satisfying
\(\sum_{\pi \in S_N} b(\pi) \le C_{\mathrm{loss}}(D)\,\ell^{-m}\) together with:
\begin{enumerate}
\item for every \(\pi \in S_N\) and every transposition \(j \in S_N\),
\begin{equation}
\label{eq:smoothing-step}
p_g(\pi j) \le A\, p_g(\pi) + b(\pi j);
\end{equation}
\item for every \(\pi \in S_N\), every aligned collection \(J\) of \(s\) disjoint
switches joining two distinct cycles of \(\pi\), and every \(j \in J\),
\begin{equation}
\label{eq:smoothing}
s\,\abs{p_g(\pi j) - p_g(\pi)}
  \le A\bigl(p_g(\pi) + p_g(\pi j)\bigr) + s A\bigl(b(\pi) + b(\pi j)\bigr).
\end{equation}
\end{enumerate}
\end{proposition}

\subsection{Coalescence onto short cycle profiles}
\label{subsec:lifting}

Because both \(p_g\) and \(p_0\) are conjugacy invariant, represent any central
distribution \(p\) on \(S_N\) by its density \(F(M) = N!\,p(\pi)\) on integer
partitions \(M \vdash N\) (multisets of cycle lengths including fixed points \(m_1\))
with respect to the uniform cycle-type weights (the \(\theta = 1\) Ewens sampling
weights~\cite{Ewens1972})
\[
w(M) = \prod_{i \ge 1} \frac{1}{i^{m_i}\, m_i!},
\qquad
\sum_{M \vdash N} w(M) = 1.
\]
Writing \(E_N[X] = \sum_{M \vdash N} w(M) X(M)\), we have
\(E_N\abs{F - P} = 2\,\dtv(p, q)\) for any two central laws with densities \(F, P\).

For any \(1 \le j \le N\), adding a single cycle of length \(j\) to a partition
\(U \vdash N - j\) satisfies \(w(j + U)\, j(m_j(U) + 1) = w(U)\), yielding the exact
cycle-removal identity \(E_N[j m_j F] = E_{N-j}[F(j + U)]\). Let \(G(M) = N!\, b(\pi)\)
be the exceptional density from Proposition~\ref{prop:smoothing}, with
\(E_N[G] \le \delta = C_{\mathrm{loss}}(D) \ell^{-m}\). Merging a cycle of length
\(j \le N/2\) with any of the remaining \(N - j\) particles via the single-step bound
\eqref{eq:smoothing-step} yields \((N - j) E_N[j m_j (F - G)] \le A E_N[\sum_{c > j} c m_c F] \le A N\).
For a cutoff \(K \in \Nat\), define the cumulative long-cycle merge cost
\begin{equation}
\label{eq:debt}
T_K(M) = \sum_{j > K} \frac{m_j(M)}{j + 1}.
\end{equation}
Summing the telescoping identity \(\frac{1}{j(j+1)} = \frac{1}{j} - \frac{1}{j+1}\)
over \(K < j \le N/2\) and bounding \(j > N/2\) directly gives
\begin{equation}
\label{eq:debt-mean}
E_N[T_K F] \le \frac{2 A + N \delta}{K + 1} + \frac{4}{N}.
\end{equation}

Given a partition \(M \vdash N\), repeatedly merge all cycles of length \(> K\) into
the longest cycle of \(M\) to reach a target partition \(M^\ast \vdash N\) having at
most one cycle of length \(> K\). Notice that \(M^\ast\) depends only on \(N\) and the
short cycle profile \(M_{\le K} = (m_1,\dots,m_K)\). Every intermediate partition
encountered along this coalescence path has the form \(j + U\) with \(U \le M\)
(submultiset inclusion), so the sum of exceptional densities along the path is bounded
by the path-independent majorant
\[
B_G(M) = \sum_{j=1}^N \sum_{\substack{U \vdash N - j \\ U \le M}} G(j + U),
\]
which satisfies \(E_N[B_G] \le N E_N[G] \le N \delta\) by submultiplicativity
\(w(U + V) \le w(U) w(V)\) and the removal identity. Iterating \eqref{eq:smoothing} along the coalescence path on the event
\(\{16 A T_K(M) \le 1\}\) yields
\[
\abs{F(M^\ast) - F(M)} \le 16 A T_K(M) F(M) + 16 A N B_G(M) =: D_F(M),
\]
while on \(\{16 A T_K(M) > 1\}\) trivially \(F(M) \le D_F(M)\). Thus
\(\abs{F(M) - \ind_{16 A T_K \le 1} F(M^\ast)} \le D_F(M)\) holds for every
\(M \vdash N\). Applying the same estimate to a second central density \(P\) with
common constants \((A, \delta)\) and testing with the bounded short-profile sign
function \(f(M_{\le K}) = \sgn(F(M^\ast) - P(M^\ast))\) yields the lifting lemma.

\begin{lemma}[Coalescence lifting onto short counts]
\label{lem:lifting}
Suppose two central densities \(F, P\) on \(S_N\) (\(N \ge 1\)) satisfy
\eqref{eq:smoothing-step}--\eqref{eq:smoothing} with common constants \(A \ge 1\) and
total exceptional mass \(\le \delta\). If \(E_N[f(M_{\le K})(F - P)] \le x\) for every
test \(f : \Nat^K \to [-1, 1]\), then
\begin{equation}
\label{eq:lifting}
2\,\dtv(p, q) = E_N\abs{F - P}
  \le x + 64 A\left(\frac{2 A + N \delta}{K + 1} + \frac{4}{N} + N^2 \delta\right).
\end{equation}
\end{lemma}

\subsection{The finite-ratio uniform gap}
\label{subsec:gap}

We now assemble Theorem~\ref{thm:diffusive-tv}(1) and Theorem~\ref{thm:joint-gap}(2)--(3).
Let \((\ell_n, N_n, g_n, \beta_n)\) be diffusive with \(\beta_n / \ell_n^2 \to b \in (0,\infty]\).
Fix \(k \in \Nat\) and a count vector \(v = (v_1,\dots,v_k) \in \Nat^k\), and let
\(m = \sum_{j=1}^k j v_j\). Choose a permutation \(\sigma \in S_m\) with exactly \(v_j\)
cycles of length \(j\). By conjugacy invariance, for all \(N \ge m\),
\begin{equation}
\label{eq:binomial-moment}
\E_g\left[\prod_{j=1}^k \binom{C_j}{v_j}\right]
  = \frac{(N)_m\, \Pr_g(E_{e,\sigma})}{\prod_{j=1}^k j^{v_j}\, v_j!}.
\end{equation}
At finite \(b \in (0, \infty)\), Proposition~\ref{prop:closed-limit} directly compares
\((N_n)_m \Pr_{g_n}(E_{e,\sigma})\) against the unnormalized \(m\)-particle free trace
\(M_0^{(m)}(\sigma) = \prod_{j=1}^k \bigl(\sum_p \ee^{-j \beta_n \varepsilon_{\ell_n}(p)}\bigr)^{v_j}\).
Centering the lattice frequencies \(p_a \in \Z/\ell\Z\) in \([-\ell/2, \ell/2)\) gives
a uniform summable majorant \(\exp(-16 j b_0 z^2)\) on \(\Z\), so dominated convergence
sends each factor \(\sum_p \ee^{-j \beta_n \varepsilon_{\ell_n}(p)}\) to \(\theta(j b)\).
At \(b = \infty\), the cold-limit bound of Section~\ref{subsec:cold-contraction} directly
forces \((N_n)_m \Pr_{g_n}(E_{e,\sigma}) \to 1\). Together (and specializing the same
two estimates to \(g_n = 0\)), every mixed binomial moment \eqref{eq:binomial-moment}
converges to \(\prod_{j=1}^k \nu_j(b)^{v_j} / v_j!\) for both \(p_{g_n}\) and \(p_0\).

To invert binomial moments into individual count probabilities without invoking
unbounded generating functions, we apply the elementary alternating truncation
inequality: for all \(q, x, R \in \Nat\),
\begin{equation}
\label{eq:binom-inversion}
\left\lvert
  \ind_{x = q}
  - \sum_{t=0}^{R-1} (-1)^t \binom{q + t}{q} \binom{x}{q + t}
\right\rvert
  \le \binom{q + R}{q} \binom{x}{q + R}.
\end{equation}
Holding \(R\) fixed as \(n \to \infty\) converts the right-hand side into
\(\nu^q \nu^R / (q! R!)\), which vanishes as \(R \to \infty\); iterating one coordinate
at a time (preserving nonnegative weights) proves pointwise convergence
\(\Pr_{g_n}(C_{\le K} = m) \to Q_{b,K}(m)\) and
\(\Pr_0(C_{\le K} = m) \to Q_{b,K}(m)\) for every \(K \in \Nat\) and \(m \in \Nat^K\).

Because \(Q_{b,K}\) sums to \(1\), for any \(\varepsilon > 0\) and fixed \(K\) we may
pick a finite subset \(S \subset \Nat^K\) carrying mass \(> 1 - \varepsilon/8\) under
\(Q_{b,K}\); then eventually \(\sup_{\abs{f} \le 1} E_{N_n}[f(M_{\le K})(F_{g_n} - F_0)] < \varepsilon\).
Choosing \(m = 7 > 6\) in Proposition~\ref{prop:smoothing} makes
\(N_n^2 \delta_n \le 4 C_{\mathrm{loss}}(D) \ell_n^{-1} \to 0\) (since
\(N_n \le 2 \ell_n^3\)), so Lemma~\ref{lem:lifting} gives \(\dtv(p_{g_n}, p_0) \to 0\)
along every diffusive sequence with converging \(\beta_n / \ell_n^2 \to b \in (0,\infty]\).
To drop the convergence hypothesis on \(\beta_n / \ell_n^2\) and prove
Theorem~\ref{thm:diffusive-tv}(1), note that \((\beta_n / \ell_n^2)^{-1}\) eventually
lies in the compact interval \([0, b_0^{-1}]\); any subsequence along which
\(\dtv(p_{g_n}, p_0) \ge \varepsilon\) therefore contains a further subsequence along
which \(\beta_{n_r} / \ell_{n_r}^2 \to b \in (0, \infty]\), contradicting the
fixed-ratio result.

For Theorem~\ref{thm:joint-gap}(2), comparing \(p_{g_n}\) against the uniform law
\(U_{N_n}\) (density \(P \equiv 1\), which trivially satisfies
\eqref{eq:smoothing-step}--\eqref{eq:smoothing} with \(A \ge 1\) and \(\delta = 0\)) yields the lower bound
\(\liminf_n \dtv(p_{g_n}, U_{N_n}) \ge D_b\) by projecting onto finite
subsets \(S \subset \Nat^k\), together with the matching upper bound
\(\limsup_n \dtv(p_{g_n}, U_{N_n}) \le D_b\) by applying
Lemma~\ref{lem:lifting} with \(x = 2 D_b + \varepsilon\) for large \(K\).

For Theorem~\ref{thm:joint-gap}(3), \(D_\infty = 0\) is immediate because
\(\nu_j(\infty) = 1/j\) matches the uniform limit. At any finite \(b > 0\), every
nonzero \(z \in \Z^3\) satisfies \(\abs{z}^2 \ge 1\), giving \(\theta(b) > 1\) and
already on the single event \(\{C_1 = 0\}\) a strict lower bound
\(D_b \ge \tfrac{1}{2}(\ee^{-1} - \ee^{-\theta(b)}) > 0\) (indeed
\(D_b \ge \dtv(Q_{b,1}, Q_{\infty,1}) \ge \ee^{-1} - \ee^{-\theta(b)}\)). On the
other hand, factoring out \(\ee^{-4\pi^2 b (j-1)}\) from every nonzero mode yields
\[
0 \le \nu_j(b) - \frac{1}{j}
  = \frac{\theta(j b) - 1}{j}
  \le (\theta(b) - 1)\, \ee^{-4\pi^2 b (j - 1)},
\]
proving convergence of \(s_b = \sum_{j=1}^\infty (\nu_j(b) - 1/j)\). For every \(k\)
and every \(m \in \Nat^k\), using \(\nu_j(b) \ge 1/j\) in the Poisson factors gives the
pointwise overlap inequality
\(Q_{b,k}(m) \ge \exp(-\sum_{j=1}^k (\nu_j(b) - 1/j)) Q_{\infty,k}(m) \ge \ee^{-s_b} Q_{\infty,k}(m)\),
from which \(\abs{Q_{b,k}(m) - Q_{\infty,k}(m)} \le Q_{b,k}(m) + Q_{\infty,k}(m) - 2 \ee^{-s_b} Q_{\infty,k}(m)\).
Summing over \(m \in \Nat^k\) and taking the supremum over \(k\) gives
\(D_b \le 1 - \ee^{-s_b} < 1\), establishing \eqref{eq:finite-gap}.

\subsection{Joint short--long limit at nonnegative temperatures}
\label{subsec:joint-zero}

We verify the stick-breaking limit on \(\ell^1(\Nat)\) directly. For any
\(u \in [0,1]^\Nat\), adding the \((r+1)\)-th nonnegative stick piece weakly increases
each ranked coordinate of \(G_r(u)\) while keeping the \(\ell^1\) sum bounded by \(1\).
Hence for \(r \le r'\), \(\norm{G_{r'}(u) - G_r(u)}_1 = \norm{G_{r'}(u)}_1 - \norm{G_r(u)}_1\),
making \((G_r(u))_{r \ge 0}\) Cauchy in \(\ell^1(\Nat)\) for every \(u \in [0,1]^\Nat\).
Its pointwise limit \(\mathrm{pd}(u)\) is therefore nonnegative, nonincreasing, and
obeys \(\norm{\mathrm{pd}(u)}_1 \le 1\). Under the uniform permutation \(U_N\) for any \(N \ge 1\), the
cycle containing a fixed label has length uniform on \(\{1,\dots,N\}\), and deleting
that cycle leaves a uniform permutation on the remaining elements. Coupling each discrete draw with a continuous uniform draw on \([0,1]\) (as in
quantitative GEM couplings~\cite{ArratiaBarbourTavare2006}) shows that for every
\(C\)-Lipschitz function \(f : \ell^1(\Nat) \to [0,1]\) and every \(N \ge 1\),
\begin{equation}
\label{eq:uniform-pd}
\bigl\lvert E_N\bigl[f(p^\downarrow)\bigr] - \E\bigl[f(G_r)\bigr] \bigr\rvert
  \le C\, 2^{-r} + \frac{2 C r}{N}.
\end{equation}
Since \(\E[f(G_r)] \to \E_{\PD(1)}[f]\) as \(r \to \infty\) by dominated convergence,
\eqref{eq:uniform-pd} yields \(E_N[f(p^\downarrow)] \to \E_{\PD(1)}[f]\) as
\(N \to \infty\); testing \eqref{eq:uniform-pd} with \(f(x) = 1 - \min(\norm{x}_1, 1)\)
(which vanishes on every finite-box cycle partition \(p^\downarrow\) for \(N \ge 1\))
yields \(\E_{\PD(1)}[1 - \min(\norm{x}_1, 1)] = 0\), whence
\(\norm{\mathrm{pd}(u)}_1 = 1\) holds \(\mu_{\mathrm{unif}}\)-almost surely.

Moreover, inserting \(m\) fixed short-cycle elements changes \(p^\downarrow\) by at
most \(2 m / N\) in \(\ell^1\). Multiplying by the binomial moments of
\eqref{eq:binomial-moment} and applying the finite inversion \eqref{eq:binom-inversion}
establishes asymptotic independence of \(C_{\le k}\) and \(p^\downarrow\) under \(U_N\):
for every \(K \ge k\), finite subset \(S \subset \Nat^K\), and bounded Lipschitz
function \(g\) on \(\Nat^k \times \ell^1(\Nat)\), the uniform law satisfies the
product limit \(Q_{\infty,k} \otimes \PD(1)\). To pass to the interacting law
\(p_{g_n}\), consider the truncated reweighted short-cycle function
\[
P_{K,S}(M) = \ind_{M_{\le K} \in S}\, \frac{Q_{b,K}(M_{\le K})}{Q_{\infty,K}(M_{\le K})}.
\]
Because \(P_{K,S}\) depends only on the short profile \(M_{\le K}\), it is constant
along coalescence paths (\(P_{K,S}(M^\ast) = P_{K,S}(M)\) and
\(P_{K,S}(j + U) = P_{K,S}(U)\) for every \(j > K\)), although its expectation
\(E_n[P_{K,S}] \to Q_{b,K}(S)\) is generally strictly below \(1\). Whenever \(n \ge B\) implies \(E_n[P_{K,S}] \le 2\), the exact cycle-removal identity
bounds its weighted merge cost directly by \(E_N[T_K P_{K,S}] \le 2/(K + 1) + 8/N\)
for all \(N \ge \max(1, 2 B)\). Combining this weighted merge-cost estimate with the
smoothness of \(F_{g_n}\) alone yields a weighted lifting inequality for every
\(N \ge \max(1, 2 B)\): whenever
\(E_N[f(M_{\le K})(F_{g_n} - P_{K,S})] \le x\) for all \(f : \Nat^K \to [-1, 1]\),
\[
E_N\abs{F_{g_n} - P_{K,S}}
  \le x + 2\left(\mathcal{E}_N(K, A, \delta) + 16 A\Bigl(\frac{2}{K + 1} + \frac{8}{N}\Bigr)\right),
\]
where \(\mathcal{E}_N(K, A, \delta) = 16 A((2A + N\delta)/(K+1) + 4/N + N^2 \delta)\)
is the one-sided coalescence error of \(F_{g_n}\). Consequently, for any
\(\varepsilon > 0\) and fixed \(k\), there exist \(K \ge k\) and a finite set
\(S \subset \Nat^K\) such that eventually \(E_{N_n}\abs{F_{g_n} - P_{K,S}} < \varepsilon\).
Testing against the centered observables
\(\ind_{C_{\le k} = m}\,\bigl(f(p^\downarrow) - \E_{\PD(1)}[f]\bigr)\) (which have
modulus at most \(1\) when \(0 \le f \le 1\)) transfers uniform asymptotic independence
to \(p_{g_n}\) for every atom \(m \in \Nat^k\) and bounded Lipschitz test \(f\),
yielding weak convergence of \((C_{\le k}, p^\downarrow)\) on
\(\Nat^k \times \ell^1(\Nat)\) to \(Q_{b,k} \otimes \PD(1)\) for all bounded
continuous test functions, proving Theorem~\ref{thm:joint-gap}(1).

Finally, to prove Theorem~\ref{thm:thermal-diffusion} for absolute-temperature
sequences allowing infinitely many exact \(T_n = 0\) entries, we construct a
positive-temperature auxiliary sequence by replacing each \(T_n = 0\) entry with
\(\tilde{\beta}_n = (n + 1)\ell_n^2\) while leaving \(\tilde{\beta}_n = T_n^{-1}\)
unchanged whenever \(T_n > 0\). Because \(T_n \ell_n^2 \le C\), the auxiliary sequence
is diffusive. At any index with \(T_n = 0\), Proposition~\ref{prop:zero-temp} gives
\(p_{g_n}^{(0)} = p_0^{(0)} = U_{N_n}\), so \(\dtv(p_{g_n}^{(0)}, p_0^{(0)}) = 0\)
is trivially bounded by the auxiliary distance, proving part~(1). If
\(T_n \ell_n^2 \to c\), then \(\tilde{\beta}_n^{-1} \ell_n^2 \to c\) as well: when
\(c > 0\), eventually \(T_n > 0\) so the true and auxiliary laws agree eventually; when
\(c = 0\), the auxiliary sequence has \(\tilde{\beta}_n / \ell_n^2 \to \infty\), so
Theorem~\ref{thm:joint-gap}(2) forces its total variation distance to \(U_{N_n}\)
(and hence to \(p_{g_n}^{(T_n)}\) at every \(T_n = 0\) index) to vanish. Since a
vanishing total variation discrepancy perturbs expectations of any bounded continuous
test \(f\) by at most \(2 \norm{f}_\infty \dtv\), both the uniform gap and the joint
limit transfer verbatim to \(p_{g_n}^{(T_n)}\).

\section{Healing-Scale Worldline Selection Below Diffusion Time}
\label{sec:mesoscopic}

We now turn to the mesoscopic dilute window \(\mathcal{W}(G, \Theta)\) of
\eqref{eq:in-window}, where \(h = (g\rho)^{-1/2} \to \infty\) and
\(\log \ell = o(B)\) with \(B = \rho h^3 = h / g\), but the box size \(\ell\) may
greatly exceed the thermal diffusion scale \(\sqrt{\beta}\). Because global particle
exchanges across the entire torus are no longer available in a single diffusive step,
we work locally on the healing length \(h\), introducing a two-wing path
disintegration and a repulsive inclusion--exclusion selection law that produces
independent left and right within-cell permutation symmetries without assuming
independence across particles.

Fix \(G, \Theta \in \R\) and set \(D = \max(10^6, G, \Theta)\). For every positive
temperature \(T \in (0, \Theta g \rho]\) in \(\mathcal{W}(G, \Theta)\), setting
\(\beta = T^{-1}\) gives
\begin{equation}
\label{eq:meso-beta}
h^2 = \frac{1}{g \rho} \le D \beta.
\end{equation}
Throughout this section and Sections~\ref{subsec:det-law}--\ref{subsec:recovery}, we
treat the large-box branch \(\ell / h \to \infty\) (where eventually
\(h \ge D^{500}\) and \(\ell \ge D^{100} h\)); bounded aspect ratios \(\ell / h \le R\)
are closed separately in Section~\ref{subsec:narrow}.

\subsection{Two-wing disintegration}
\label{subsec:two-wing}

Set \(\tau = (h / D)^2\), so that \(8 \tau \le \beta\) by \eqref{eq:meso-beta}.
For each mesh integer \(n \ge 1\), let \(P_n\) be the discrete-time transfer matrix
on an interval of length \(2 \tau\) consisting of \(2 n\) steps of size \(\tau / n\),
with path-space weight \(W_n(w)\) on discrete-time trajectory families \(w\) starting
at \(w_{\mathrm{start}} = X\) and ending at \(w_{\mathrm{end}}\). Define the outer
propagator \(U_n = P_n \ee^{-(\beta - 8\tau) H} P_n\), which is entrywise nonnegative
and invariant under simultaneous particle relabeling. Splitting the full thermal circle
of length \(\beta\) at a common configuration face \(X \in \Lambda^N\) assigns to each
triple \((X, w, v)\) of a common starting configuration and two outward path families
\(w, v\) of duration \(2\tau\) the nonnegative weight
\begin{equation}
\label{eq:two-wing}
\mathcal{S}_n(X, w, v; \pi)
  = W_n(w)\, W_n(v)\, U_n\bigl(v_{\mathrm{end}},\, w_{\mathrm{end}} \circ \pi\bigr).
\end{equation}
Summing \eqref{eq:two-wing} over \((X, w, v)\) reproduces the discrete-time twisted
trace \(\Tr(U_\pi P_n U_n P_n)\), which converges to \(M_g(\pi)\) as \(n \to \infty\)
at fixed \((\ell, N, g, \beta)\). Furthermore, summing over \(\pi \in S_N\) yields the
same single-wing marginal on both wings \(w\) and \(v\). Let \(W\) denote the total
discrete mass \(\sum_{\pi, X, w, v} \mathcal{S}_n(X, w, v; \pi)\), distinguished from
the exact continuous-time total mass \(Z = Z_{\mathrm{tot}}\) while \(n\) is finite.
All large-box bounds are proved in the iterated limit where each box
\((\ell, N, g, \beta)\) is fixed first and the mesh \(n \to \infty\) is taken inside
each fixed box; no common mesh is ever imposed across boxes.

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Stealth, font=\footnotesize]
\begin{scope}[shift={(0,0)}]
  \node[anchor=north west, inner sep=2pt] at (-0.35,4.48) {\bfseries (a)};

  \def\rA{1.25}
  \def\rB{1.25}
  \coordinate (c1) at (1.35,2.05);
  \coordinate (c2) at (4.75,2.05);

  \draw[diffink, thick] (c1) circle (\rA);
  \draw[diffink, thick, -{Stealth[length=4.5pt]}]
    ($(c1)+(118:\rA)$) arc (118:100:\rA);
  \draw[diffink, thick, -{Stealth[length=4.5pt]}]
    ($(c1)+(278:\rA)$) arc (278:260:\rA);

  \draw[mesoink, thick] (c2) circle (\rB);
  \draw[mesoink, thick, -{Stealth[length=4.5pt]}]
    ($(c2)+(62:\rB)$) arc (62:80:\rB);
  \draw[mesoink, thick, -{Stealth[length=4.5pt]}]
    ($(c2)+(262:\rB)$) arc (262:280:\rB);

  \foreach \ang/\lbl/\k in {48/u/0, 0/\pi u/1, -48/\pi^2 u/2} {
    \coordinate (a\k) at ($(c1)+(\ang:\rA)$);
    \fill[diffink] (a\k) circle (2.2pt);
  }
  \foreach \ang/\lbl/\k in {132/v/0, 180/\pi v/1, 228/\pi^2 v/2} {
    \coordinate (b\k) at ($(c2)+(\ang:\rB)$);
    \fill[mesoink] (b\k) circle (2.2pt);
  }

  \node[left=3pt, diffink, font=\scriptsize] at (a0) {\(u\)};
  \node[left=3pt, diffink, font=\scriptsize] at (a1) {\(\pi u\)};
  \node[left=3pt, diffink, font=\scriptsize] at (a2) {\(\pi^2 u\)};
  \node[right=3pt, mesoink, font=\scriptsize] at (b0) {\(v\)};
  \node[right=3pt, mesoink, font=\scriptsize] at (b1) {\(\pi v\)};
  \node[right=3pt, mesoink, font=\scriptsize] at (b2) {\(\pi^2 v\)};

  \draw[accentver, thick, dashed, <->] ($(a0)+(0.08,0)$) -- ($(b0)+(-0.08,0)$)
    node[midway, above=1pt, font=\scriptsize] {\(j_0\)};
  \draw[accentver, thick, dashed, <->] ($(a1)+(0.08,0)$) -- ($(b1)+(-0.08,0)$)
    node[midway, above=1pt, font=\scriptsize] {\(j_1\)};
  \draw[accentver, thick, dashed, <->] ($(a2)+(0.08,0)$) -- ($(b2)+(-0.08,0)$)
    node[midway, above=1pt, font=\scriptsize] {\(j_2\)};

  \node[align=center, font=\scriptsize, subgray] at (3.05,0.28)
    {\(s\) disjoint aligned switches \(J\):\\
     \(\pi j \sim \text{merged}\),\quad \(\pi j l \sim \pi\) (\(j \neq l\))};
\end{scope}

\begin{scope}[shift={(7.15,0)}]
  \node[anchor=north west, inner sep=2pt] at (-0.25,4.48) {\bfseries (b)};

  \draw[line width=0.9pt] (3.15,0.85) -- (3.15,3.62);
  \draw[line width=0.5pt, subgray] (3.15,3.62) -- (3.15,4.28);
  \node[anchor=south, font=\scriptsize\bfseries, inner sep=1pt] at (3.15,4.30) {Common face \(X\)};

  \fill[difffill, opacity=0.75] (1.05,0.95) rectangle (3.10,3.55);
  \fill[mesofill, opacity=0.85] (3.20,0.95) rectangle (5.25,3.55);

  \draw[diffink, semithick, dashed] (1.05,0.95) -- (1.05,3.55);
  \draw[mesoink, semithick, dashed] (5.25,0.95) -- (5.25,3.55);
  \node[anchor=south, diffink, align=center, font=\scriptsize, inner sep=1pt] at (1.80,3.60)
    {Left wing \(w\)\\[-1pt](\(T,\thinspace x\)-cells)};
  \node[anchor=south, mesoink, align=center, font=\scriptsize, inner sep=1pt] at (4.50,3.60)
    {Right wing \(v\)\\[-1pt](\(U,\thinspace y\)-cells)};

  \draw[diffink, thick] (3.15,3.10) .. controls (2.55,3.30) and (1.75,2.95) .. (1.05,3.15);
  \draw[diffink, thick] (3.15,2.25) .. controls (2.45,2.05) and (1.75,2.50) .. (1.05,2.30);
  \draw[diffink, thick] (3.15,1.40) .. controls (2.50,1.55) and (1.70,1.25) .. (1.05,1.45);

  \draw[mesoink, thick] (3.15,3.10) .. controls (3.80,2.95) and (4.55,3.35) .. (5.25,3.15);
  \draw[mesoink, thick] (3.15,2.25) .. controls (3.85,2.45) and (4.55,2.00) .. (5.25,2.25);
  \draw[mesoink, thick] (3.15,1.40) .. controls (3.80,1.20) and (4.55,1.55) .. (5.25,1.40);

  \fill[accentver] (3.15,3.10) circle (2.3pt);
  \fill[diffink] (3.15,2.25) circle (2.2pt);
  \draw[black, fill=white, line width=0.8pt] (3.15,1.40) circle (2.4pt);
  \node[right=4pt, font=\scriptsize, accentver] at (3.15,3.30) {\(e(i)\)};
  \node[left=4pt, font=\scriptsize] at (3.15,1.20) {root \(A_0\)};

  \draw[subgray, thick, -{Stealth[length=4.5pt]}]
    (5.25,2.25) .. controls (5.95,2.25) and (5.95,0.45) .. (3.15,0.45)
    .. controls (0.35,0.45) and (0.35,2.25) .. (1.05,2.25);
  \node[below=1pt, font=\scriptsize, subgray] at (3.15,0.42)
    {Outer propagator \(U_n(v_{\mathrm{end}}, w_{\mathrm{end}} \circ \pi)\)};

  \draw[diffink, semithick, <->] (1.95,2.40) -- (1.95,2.95);
  \draw[mesoink, semithick, <->] (4.35,1.55) -- (4.35,2.08);
\end{scope}
\end{tikzpicture}
\caption{Geometric proof mechanisms in the diffusive and mesoscopic regimes.
(a) Aligned switches \(J = \{j_0,\dots,j_{s-1}\}\) joining two distinct long cycles
(Section~\ref{subsec:smoothing}): every single switch \(\pi j\) lies in the same
merged conjugacy class, whereas every pair \(\pi j l\) (\(j \neq l\)) returns to the
conjugacy class of \(\pi\), enabling the second-moment bound via
\(P_\pi((\sum_{j \in J} Z_j)^2) \ge 0\).
(b) Two-wing path disintegration (Section~\ref{subsec:two-wing}): from a common
configuration face \(X\), left and right wings \(w, v\) of duration \(2\tau\) are
joined by \(U_n(v_{\mathrm{end}}, w_{\mathrm{end}} \circ \pi)\). Probabilistic
inclusion--exclusion selection produces independent left (\(T\), preserving
\(x\)-cells) and right (\(U\), preserving \(y\)-cells) swap symmetries (vertical double
arrows), which feed into the determinantal hitting estimate to reach root cell \(A_0\)
(Section~\ref{sec:routing}).}
\label{fig:mechanisms}
\end{figure}

\subsection{Healing-scale occupation tails}
\label{subsec:tails}

The local particle statistics on healing-scale cells start from three canonical
sector inequalities proved at \(u = g\rho = h^{-2}\) using translation-averaged
creation/annihilation tests (avoiding any volume-dependent denominator):
\begin{enumerate}
\item For every weak site potential of amplitude \(\le u\) and every sector
\(N/2 \le j \le N\), adding one particle increases the canonical free energy by at
most \(D^{12} u\).
\item Under the same potentials and for \(3N/4 \le j \le N\), the local expected
occupation is bounded above by \(D^{17} \rho\).
\item For every nonnegative potential \(0 \le w \le u / D^{10}\) and every center
\(x \in \Lambda\), the local density weighted by the free heat kernel at time
\((D^{60} h)^2\) is bounded below by \(\rho / D^{450}\).
\end{enumerate}

Exponentiating these static sector bounds yields exponential upper and lower tails on
the scale \(B = \rho h^3\): the shortage probability for the heat-weighted density
decays at least as \(\exp(-B / D^{466})\). Truncating the distant tail of the free
heat kernel shows that outside an exponentially small event, every ball of inner
radius \(r_{\mathrm{in}}(D)\, h\) contains at least \(c_0 B\) particles with
\(c_0 = 1 / (4 D^{452})\).

On the path side, equip \(\Lambda = (\Z / \ell \Z)^3\) with the periodic
maximum-coordinate distance
\(\mathrm{dist}(c, x) = \max_{a = 1, 2, 3} \min_{m \in \Z} \abs{c_a - x_a + m \ell}\)
(which also defines the balls and spacing conventions used below). Deleting any marked
subset of trajectories while retaining all repulsions among the remaining trajectories
dominates the deleted trajectories by independent free bridges multiplied by smoothed
endpoint annihilation forms. Consequently, for each fixed admissible box and every
\(s\) with \(0 < 2 s \le D^{-2}\), there is a mesh threshold such that on all
sufficiently fine meshes \(n\), uniformly over all centers \(c \in \Lambda\) and all
nonnegative single-path functionals \(f(w_i)\) whose free-bridge kernel \(Q_f(x, y)\)
(integrating \(\ee^{f(w_i)} - 1\) over free single-particle paths from \(x\) to \(y\))
obeys the exponentially weighted growth bound
\begin{equation}
\label{eq:wing-hyp}
\sum_{x, y \in \Lambda}
  \exp\!\left(\frac{\mathrm{dist}(c, x) + \mathrm{dist}(c, y)}{8 h}\right) Q_f(x, y)
  \le \frac{s h^3}{C_1(D)},
\end{equation}
the single-wing marginal satisfies
\begin{equation}
\label{eq:wing-test}
\sum_{w} \mathrm{weight}(w)\, \exp\!\left(\sum_{i=1}^N f(w_i)\right)
  \le 6(N + 1) Z \exp\!\bigl(s\, C_2(D)\, B\bigr).
\end{equation}
Because \(N \le 2 \ell^3\) and \(\log \ell = o(B)\), the polynomial prefactors
\(N + 1\), the number of ball centers, and the number of cell pairs are all absorbed
into \(\exp(-b B)\). Applying \eqref{eq:wing-test} to local endpoint crowding, large
single-path displacements, and aggregate contact costs against external paths proves
that for every prescribed \(\eta > 0\) there exist extraction parameters and \(d > 0\)
such that, outside an event of total weight \(\le Z \ee^{-b B}\), every center
\(x \in \Lambda\) simultaneously satisfies:
\begin{enumerate}
\item the inner ball of radius \(r_{\mathrm{in}} h\) holds at least \(c_0 B\)
particles;
\item the outer ball of radius \(r_{\mathrm{out}} h\) holds at most \(d B\)
particles;
\item at most \(\eta B\) particles in the outer ball fail the local crowding,
displacement, or external-contact admissibility criteria.
\end{enumerate}

\subsection{Alternating repulsive subset selection}
\label{subsec:marking}

Cover \(\Lambda\) by two staggered periodic cubic cell partitions \(x, y : \Lambda \to \mathcal{C}\),
absorbing any remainder sites along each axis into the final (or wrapped) cell via
clamped coordinate labels so that no divisibility of \(\ell\) is assumed and no thin
boundary cells arise. The number of cells \(V_c = \abs{\mathcal{C}}\) satisfies
\(V_c h^3 \le \ell^3\). By construction, for every adjacent cell pair \((z, z')\) with
\(z' = z\) or \(z' = z + \hat{e}_a\) (\(a \in \{1,2,3\}\)), the overlap
\(\{u \in \Lambda : x(u) = z,\; y(u) = z'\}\) contains an inner ball, while each cell
is contained in the outer ball of its center.

To obtain exact within-cell swap symmetry without assuming independence among marked
particles, declare two admissible candidate paths adjacent if either pair of endpoints
lies within a short interaction radius, and thin the candidates with auxiliary fair
coins to isolate an admissible subset \(I\). Crucially, the admissibility criteria for
a subset \(I\) bound endpoint spacing, cell membership, displacement, and contact cost
strictly against the \emph{exterior} paths outside \(I\). Because the exterior-cost
condition weakens as \(I\) enlarges, the union of all admissible subsets is itself
admissible, yielding a canonical maximal selection \(I\) that remains invariant under
any admissible rewiring inside \(I\) holding the auxiliary coins and exterior paths
fixed, preserving starting endpoints, applying a within-cell permutation to the
finishing endpoints of \(I\), and replacing the paths in \(I\) by motion-bounded paths
satisfying the displacement cutoff.

Given \(I\) and the fixed exterior paths \(w_j\) (\(j \notin I\)), once the extraction
parameters are fixed there exist strictly positive constants \(t_0 > 0\) and \(C > 0\)
uniform across all admissible boxes and sufficiently fine meshes such that for each
\(i \in I\) the scaled, motion-restricted, exterior-interacting single-bridge measure
\[
a_i(u) = h^3\, w_{x_i, y_i}^{\mathrm{free}}(u)\,
  \ind_{\{\mathrm{motion}(u) \le H h\}}\,
  \exp\!\left(-\sum_{j \notin I} c(u, w_j)\right)
\]
has total mass \(16 t_0 \le \sum_u a_i(u) \le C\), together with symmetric nonnegative
pairwise majorants \(\epsilon_{ij} = \epsilon_{ji}\) satisfying
\(\sum_{j \in I \setminus \{i\}} \epsilon_{ij} \le t_0\) and
\(\sum_u a_i(u)\, c(u, v) \le \epsilon_{ij}\) for every \(i \neq j\) in \(I\) and
every path \(v\) in the support of \(a_j\). For \(S \subseteq I\), let \(Z(S)\) be the
interacting partition function of the bridges in \(S\) built from the one-bridge
measures \(a_i\) and mutual repulsions \(\exp(-\sum_{\{i,j\}\subset S} c(u_i, u_j))\).
Set \(b = 4 t_0 > 0\) and define the alternating residual sum and subset law by
\begin{equation}
\label{eq:mark-law}
R(S) = \sum_{J \subseteq S} (-b)^{\abs{J}} Z(S \setminus J),
\qquad
\Pr(T) = \frac{b^{\abs{T}} R(I \setminus T)}{Z(I)}
\qquad (T \subseteq I).
\end{equation}
Row-by-row telescoping when adding one bridge at a time proves inductively that
\(R(S) > 0\) for every \(S \subseteq I\) with uniform one-particle insertion ratios.
By binomial inversion, \(\sum_{T \subseteq I} \Pr(T) = 1\), so \eqref{eq:mark-law}
defines a genuine probability distribution on subsets \(T \subseteq I\) with uniformly
positive conditional odds \(b \Pr(T) \le C \Pr(T \cup \{i\})\) for every
\(i \in I \setminus T\). Extracting disjoint neighborhoods from the bounded-degree
adjacency graph and integrating the auxiliary coins yields an exponential supply
constant \(s > 0\) such that for every admissible subset \(I_0\),
\begin{equation}
\label{eq:exp-supply}
\E\bigl[\ee^{-\abs{I_0 \cap T}}\bigr] \le \ee^{-s \abs{I_0}}.
\end{equation}

\subsection{Two-sided cell symmetry}
\label{subsec:two-sided}

Because the numerator \(b^{\abs{T}} R(I \setminus T)\) in \eqref{eq:mark-law} depends on
the marked subset \(T\) only through its cardinality and the unmarked complement
\(I \setminus T\), permuting the finishing endpoints of the marked bridges in \(T\)
within their cells by \(\sigma\) leaves both the maximal selection \(I\) and
\(b^{\abs{T}} R(I \setminus T)\) invariant under admissible rewirings. Although the
interacting partition-function denominator \(Z(I)\) depends on the finishing endpoints
of \(T\) and therefore changes under \(\sigma\), constructing a symmetric forward and
reverse resampling flow between \((w, r)\) and the patched path pair \((w', r')\)
couples the forward normalization \(Z_w(I)\, Z_{w'}(I)\) identically to the reverse
normalization, canceling the partition denominators upon summing over the rewired
interior bridges. Drawing marks \(T\) on the left wing \(w\) (using \(x\)-cells) and
conditionally independent marks \(U\) on the right wing \(v\) (using \(y\)-cells) and
integrating out the trajectories \((w, v)\) at fixed \((X, T, U)\) therefore defines a
nonnegative joint permutation weight
\[
\mathcal{M}_{X,T,U}(\pi)
  = \sum_{w, v} \mathcal{S}_n(X, w, v; \pi)\, \Pr_w(T)\, \Pr_v(U)
\]
that obeys exact two-sided within-cell swap symmetry:
\begin{equation}
\label{eq:two-sided}
\mathcal{M}_{X,T,U}(\sigma \pi \tau) = \mathcal{M}_{X,T,U}(\pi)
\end{equation}
for all permutations \(\sigma\) supported on \(T\) preserving \(x(X_i)\) and all
permutations \(\tau\) supported on \(U\) preserving \(y(X_i)\) (see
Figure~\ref{fig:mechanisms}(b)). Choosing \(4 \eta \le c_0\), on the high-probability
typical wing event where both wings satisfy the local density and admissibility
estimates, every overlap ball contains at least \(c_0 B / 2\) mutually admissible
particles; applying \eqref{eq:exp-supply} twice (first for \(T\), then for
\(U\) on the surviving subset) supplies at least \(m_2 B\) doubly marked particles in
every adjacent cell pair \((z, z')\) simultaneously, with failure probability at most
\(V_c^2 (\ee^{-m_1 B} + \ee^{-m_2 B})\), where \(m_1 = s c_0 / 4\) and
\(m_2 = s m_1 / 2\).

\section{Determinantal Root-Hitting Bounds}
\label{sec:routing}

Conditioned on the common face \(X\) and the marked sets \((T, U)\), the two-sided
symmetry \eqref{eq:two-sided} reduces the mesoscopic fixed-subset problem to a purely
combinatorial question on finite permutations: given abundant doubly marked bridges
between adjacent cells on the three-dimensional periodic cell torus, show that almost
all particles reach a designated root cell before colliding on their first root hit.
We solve this via an exact averaged-row determinant identity paired with a uniform
three-dimensional torus resistance bound.

\subsection{Averaged-row determinant for missed cycles}
\label{subsec:det-law}

Let \(I = R \sqcup S\) be a finite set partitioned into a root set \(R\) and a
non-root set \(S\), let \(V\) be a finite set of colors with coloring \(c : S \to V\),
and let \(w : \mathrm{Perm}(I) \to \R_{\ge 0}\) be a nonnegative weight invariant under
right multiplication by every within-color transposition \((i\thinspace j)\) with
\(i, j \in S\) and \(c(i) = c(j)\). For \(\pi \in \mathrm{Perm}(I)\), define the
\emph{missed set} and first-root destination map by
\begin{gather*}
M(\pi) = \bigl\{i \in S : \pi^n(i) \in S\text{ for all }n \in \Nat\bigr\}, \\
Z_i(\pi) = \begin{cases}
  \pi^{n_i}(i), & n_i = \min\{n \ge 1 : \pi^n(i) \in R\} < \infty,\\
  \bot, & i \in M(\pi).
\end{cases}
\end{gather*}
Thus \(M(\pi)\) is the largest \(\pi\)-invariant subset of \(S\), and
\(M_v(\pi) = \abs{M(\pi) \cap c^{-1}(v)}\) counts missed elements of color \(v\).

For any subset \(K \subseteq S\), write \(D = S \setminus K\) and
\(D_v = D \cap c^{-1}(v)\). Given parameters \(q : V \to \R\), define the
\(I \times I\) averaged-row matrix \(A_{K,\pi}(q)\) by
\begin{equation}
\label{eq:det-matrix}
\bigl(A_{K,\pi}(q)\bigr)_{i,\bullet} = \begin{cases}
  e_i^\top - \dfrac{q_{c(i)}}{\abs{D_{c(i)}}}
    \displaystyle\sum_{j \in D_{c(i)}} e_{\pi(j)}^\top, & i \in D,\\[1.1em]
  e_i^\top, & i \notin D,
\end{cases}
\end{equation}
with the convention \(0/0 = 0\) if \(D_{c(i)} = \emptyset\).

\begin{proposition}[Averaged-row determinantal tail bound]
\label{prop:det-tail}
Let \(w : \mathrm{Perm}(I) \to \R_{\ge 0}\) be right-invariant under within-color
transpositions on \(S\).
\begin{enumerate}
\item For every \(K \subseteq S\) and \(\pi \in \mathrm{Perm}(I)\),
\(\det A_{K,\pi}(\mathbf{1}) \ge 0\), and
\begin{equation}
\label{eq:missed-law}
\sum_{\pi} w(\pi)\,\ind_{M(\pi) = K}
  = \sum_{\pi} w(\pi)\,\ind_{\pi(K) = K}\, \det A_{K,\pi}(\mathbf{1}).
\end{equation}
\item Fix a target set of colors \(J \subseteq V\) and parameters \(C, r \ge 0\).
Suppose that for every \(\pi\) with \(w(\pi) > 0\) and every \(\pi\)-invariant
\(K \subseteq S\) satisfying \(\abs{K \cap c^{-1}(v)} < r\) for all \(v \in J\),
each \(D_v\) (\(v \in J\)) is nonempty and every color-constant test function
\(u_i = \ind_{i \in D}\, y_{c(i)}\) obeys
\begin{equation}
\label{eq:prepared}
\abs{D_v}\, y_v^2 \le C\, \mathcal{E}_\pi(u),
\qquad
\mathcal{E}_\pi(u) = \sum_{i \in I} (u_i - u_{\pi(i)})^2
\qquad (\forall v \in J).
\end{equation}
Then, setting \(b = \log(1 + (4C + 1)^{-1})\),
\begin{equation}
\label{eq:det-tail}
\sum_{\pi} w(\pi)\,\ind_{\exists v \in J :\, M_v(\pi) \ge r}
  \le \left(\sum_{\pi} w(\pi)\right) \abs{J}\,\ee^{-b r}.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
For \(T \subseteq I\), let \(a_\pi(T)\) be the determinant obtained from the identity
matrix by replacing each row \(i \in T\) with \(-e_{\pi(i)}^\top\) (a directed
forest-expansion cousin of the all-minors matrix-tree theorem~\cite{Chaiken1982}). If
\(T\) is not \(\pi\)-invariant, then \(a_\pi(T)\) vanishes; if \(K \neq \emptyset\) is
\(\pi\)-invariant, then \(\sum_{T \subseteq K} a_\pi(T) = \det(I - \ind_K P_\pi) = 0\)
because \(\ind_K\) is in the kernel. Applying this to \(M(\pi) \setminus K\) gives the
exact indicator identity \(\sum_{T \subseteq S \setminus K} a_\pi(T) = \ind_{M(\pi) = K}\)
whenever \(\pi(K) = K\). Because fixing \(\pi(K) = K\) preserves within-color swap
symmetry on \(D = S \setminus K\), Averaging over within-color permutations cancels
every term choosing two distinct rows from the same color and averages each single-color
row over \(D_v\), yielding \eqref{eq:missed-law}. In particular, applying the
empty-missed-set identity \(\sum_\sigma w(\sigma)\det A_{\emptyset,\sigma}(\mathbf{1})
= \sum_\sigma w(\sigma)\ind_{M_D(\sigma)=\emptyset}\) on the restricted non-root set
\(D = S \setminus K\) with the fiber weight
\(w(\sigma) = \ind_{\text{averaged rows of }\sigma\text{ on }D\text{ match those of }\pi}\)
yields \(\det A_{K,\pi}(\mathbf{1}) \ge 0\) for every \(\pi \in \mathrm{Perm}(I)\).

For (2), whenever \(0 \le q_z \le 1\) and \(q_v = 1\), the Dirichlet form obeys
\(\mathcal{E}_\pi(u) \le 4 u^\top A_{K,\pi}(q) u\). Replacing the single color
parameter \(q_v = 1\) by \(a \in [0,1]\) is a rank-one update of \(A_{K,\pi}(q)\),
producing a scalar \(s \in [0, 4C]\) such that
\begin{equation}
\label{eq:rank-one}
\det A_{K,\pi}(q[v \mapsto a]) = \det A_{K,\pi}(q)\,\bigl(a + (1 - a) s\bigr).
\end{equation}
When \(A_{K,\pi}(q)\) is invertible, solving \(A_{K,\pi}(q) u = \ind_{D_v}\) produces
a color-constant solution \(u\) satisfying \(y_v^2 \le 4 C y_v\) via
\eqref{eq:prepared}, so \(s = y_v \in [0, 4C]\); when \(A_{K,\pi}(q)\) is singular,
any nonzero kernel vector satisfies \(y_v = 0\) by \eqref{eq:prepared} and remains in
the kernel after the update, so both sides of \eqref{eq:rank-one} vanish. Thus no
irreducibility or non-singularity assumption is needed.

Now choose \(f_v(n) = (1 - \ee^{b(n - r)})_+\) for \(v \in J\) (and \(f_v \equiv 1\)
for \(v \notin J\)) and set \(F(K) = \prod_v f_v(\abs{K \cap c^{-1}(v)})\). By
alternating cancellation,
\(\sum_{K \subseteq S} \ind_{\pi(K) = K} \sum_{T \subseteq S \setminus K} a_\pi(T) F(K \cup T) = F(\emptyset)\).
Averaging against \(w(\pi)\) converts each \(K\)-summand into
\(w(\pi)\,\ind_{\pi(K) = K} F(K) \det A_{K,\pi}(q)\) with
\(q_v = f_v(k_v + 1)/f_v(k_v)\) (discarding terms with \(F(K) = 0\), or equivalently
adopting \(0/0 = 0\) for the ratios, which also covers \(r = 0\)). By the choice of \(b\),
\(f_v(n+1) + 4 C (f_v(n) - f_v(n+1)) \le 1\), so updating colors one by one via
\eqref{eq:rank-one} yields \(F(K) \det A_{K,\pi}(q) \le \det A_{K,\pi}(\mathbf{1})\)
whenever \(k_v < r\) for all \(v \in J\) (and \(F(K) = 0\) otherwise). Summing over
\(K\) via \eqref{eq:missed-law} yields
\(F(\emptyset) \sum_\pi w(\pi) \le \sum_\pi w(\pi) \ind_{\forall v \in J,\, M_v(\pi) < r}\),
and \(1 - F(\emptyset) \le \abs{J} \ee^{-b r}\) gives \eqref{eq:det-tail}.
\end{proof}

\subsection{Uniform cubic-torus resistance}
\label{subsec:resistance}

To verify hypothesis \eqref{eq:prepared} on the cell torus, we use a size-independent
effective-resistance inequality on every periodic three-dimensional cubic torus
(see~\cite{DoyleSnell1984} for the electrical-network framework and~\cite{Wu2004} for
spectral two-point resistance representations).

\begin{lemma}[Uniform three-dimensional cubic resistance]
\label{lem:resistance3}
Let \(\Lambda_m = (\Z / (m+3)\Z)^3\) be any periodic simple cubic torus of side
\(m + 3 \ge 3\). For every function \(u : \Lambda_m \to \R\) and all
\(y, z \in \Lambda_m\),
\begin{equation}
\label{eq:resistance3}
\bigl(u(y) - u(z)\bigr)^2
  \le 4 \sum_{a=1}^3 \sum_{x \in \Lambda_m} \bigl(u(x + e_a) - u(x)\bigr)^2.
\end{equation}
\end{lemma}

\begin{proof}
Write \(V = (m+3)^3\) and define the zero-mean Green potential
\[
G_y(x) = \sum_{p \in \Lambda_m \setminus \{0\}} \varepsilon_{m+3}(p)^{-1}\,
  \mathrm{Re}\prod_{a=1}^3 \exp\!\left(\frac{2\pi\mathrm{i}\, p_a (x_a - y_a)}{m + 3}\right).
\]
Direct spectral estimates on the dispersion~\eqref{eq:dispersion} yield
\(\sum_{p \neq 0} \varepsilon_{m+3}(p)^{-1} \le V\), whence \(\abs{G_y(x)} \le V\) for
all \(x, y \in \Lambda_m\). By Fourier orthogonality,
\((-\Delta G_y)(x) = V \ind_{x = y} - 1\). Setting \(s = G_y - G_z\) gives
\(\langle u, -\Delta s \rangle = V (u(y) - u(z))\) and
\(\langle s, -\Delta s \rangle = V (s(y) - s(z)) \le 4 V^2\). Expanding
\(0 \le \langle 4 V u - (u(y) - u(z)) s,\, -\Delta (4 V u - (u(y) - u(z)) s) \rangle\)
and dividing by \(V^2 > 0\) yields \((u(y) - u(z))^2 \le 4 \langle u, -\Delta u \rangle\),
which is \eqref{eq:resistance3}.
\end{proof}

Consider now the two-layer periodic cell graph with color set
\(\{A_x, B_x : x \in \mathcal{C}\}\) (plus singleton colors for unmarked names), where
the root set is \(R = A_0\) and \(J = \{A_x, B_x\} \setminus \{A_0\}\). Suppose every directed adjacent cell pair \(A_x \to B_{x}\) and
\(A_x \to B_{x + \hat{e}_a}\) (\(a = 1,2,3\)) carries at least \(m\) surviving bridges
while each color in \(J\) has size at most \(d\). Removing any \(\pi\)-invariant subset
\(K \subseteq S\) with \(k_v = \abs{K \cap c^{-1}(v)} < r < m\) for all \(v \in J\)
leaves at least \(m - r\) surviving bridges per adjacent pair (using \(\pi(K) = K\) so
that retained sources map to retained targets). Writing \(a_x, b_x\) for the color-constant values of \(u\)
(with \(a_0 = 0\)), splitting \(a_{x + \hat{e}_a} - a_x\) through \(b_{x + \hat{e}_a}\)
gives \((m - r) \sum_x (a_{x + \hat{e}_a} - a_x)^2 \le 4 \mathcal{E}_\pi(u)\) for each
axis \(a\). Summing over \(a = 1,2,3\) and applying Lemma~\ref{lem:resistance3} with
\(z = 0\) gives \((m - r) a_y^2 \le 48 \mathcal{E}_\pi(u)\) and, via the onsite edges
\(A_y \to B_y\), \((m - r) b_y^2 \le 98 \mathcal{E}_\pi(u)\). Thus hypothesis
\eqref{eq:prepared} holds with the explicit constant \(C = 98 d / (m - r)\).

\subsection{Excursion recovery for all particles}
\label{subsec:recovery}

To control collisions of first-root destinations within any color \(v \in J\), observe
that if two distinct elements \(i, j \in S \cap c^{-1}(v)\) satisfy \(Z_i = Z_j\), then
either both miss \(R\) (so \(i, j \in M(\pi)\)) or the excursion from one to \(R\)
passes through the other, in which case right-multiplying \(\pi\) by \((i\thinspace j)\)
traps one of them inside a closed cycle in \(S\). Within-color swap symmetry therefore
implies
\begin{equation}
\label{eq:collision}
\E\left[\sum_{i, j \in S \cap c^{-1}(v)} \ind_{Z_i = Z_j}\right]
  \le \abs{S \cap c^{-1}(v)} + 2 \abs{S \cap c^{-1}(v)}\, \E[M_v].
\end{equation}
Let \(P_v = \max_{z \in R \cup \{\bot\}} \abs{\{i \in S \cap c^{-1}(v) : Z_i = z\}}\)
be the maximum destination multiplicity in color \(v\). Clearly \(P_v^2\) is bounded by
the double sum in \eqref{eq:collision}. Combining \eqref{eq:det-tail} with
\(2 t P_v \le t^2 + P_v^2\) shows that for any \(t > 0\) satisfying
\(2 V_c d \ee^{-b r} \le r\) and \(d(1 + 4 r) \le t^2\), we obtain \(\E[P_v] \le t\), and summing over all \(V_c\)
cells bounds the maximum destination multiplicity among right-marked \(B\)-layer
elements \(U\) by \(\E[P_{\mathrm{marked}}] \le V_c t\) (excluding the unmarked
singleton colors, which are recovered separately below).

To lift this one-sided bound to the two-sided symmetry \eqref{eq:two-sided} on
\((T, U, x, y)\), form the alternating permutation on the doubled label set
\(\{A, B\} \times \{1,\dots,N\}\) sending \((A, i) \mapsto (B, \sigma(i))\) and
\((B, i) \mapsto (A, \tau(i))\), where \(\sigma\) ranges uniformly over \(x\)-color
preserving permutations supported on \(T\) and \(\tau\) is weighted by
\(\mathcal{M}_{X,T,U}(\tau)\). Stepping twice from the \(B\)-layer gives \(\sigma \tau\),
whose marginal returns to \(\mathcal{M}_{X,T,U}\) by left symmetry, and the doubled
and undoubled first-root destinations correspond via the injective relabeling
\(z \mapsto (A, \sigma^{-1} z)\), which preserves all destination multiplicities and
distinctness of root hits. The doubly marked elements \(T \cap U\) in each overlap ball
supply \(m = m_2 B\) bridges per adjacent cell pair with color sizes \(\le d B\). Choosing
\[
r = B \min\!\left(\frac{m_2}{2},\, \frac{\delta^2}{5 d}\right),
\qquad
C = \frac{196 d}{m_2},
\qquad
t = \delta B
\]
satisfies \(2 V_c d B \exp(-r \log(1 + (4C+1)^{-1})) \le r\) eventually because
\(B \to \infty\) and \(\log \ell = o(B)\), yielding
\(\E[P_{\mathrm{marked}}] \le V_c \delta B \le \delta N\) for the maximum destination
multiplicity among right-marked names \(U\).

Crucially, the destination map \(Z_i\) on \emph{all} \(N\) names depends only on
\((X, T, \pi)\) and is fixed before drawing the right marks \(U\). On the typical wing
event, at most \(\eta N\) particles fail admissibility on the right wing, while
Jensen's inequality applied to \eqref{eq:exp-supply} gives
\(\E_U\abs{I_0 \cap U} \ge s \abs{I_0}\) for any admissible subset \(I_0\). Applying
this to the largest preimage of \(Z\) recovers all \(N\) particles, including cycles
that contain no marked particle at all:
\begin{equation}
\label{eq:recover}
P_{\mathrm{all}} \le \eta N + s^{-1}\, \E_U[P_{\mathrm{marked}}].
\end{equation}
Taking \(\delta = \eta s\), using the eventual condition \(1 \le \eta N\), and
integrating out the exceptional wing events gives the unnormalized bound
\(\E_{\mathcal{S}_n}[P_{\mathrm{all}}] + W \le \eta N (4 W + 3 Z)\).

Now consider any fixed injection \(e : \{1,\dots,k\} \hookrightarrow \{1,\dots,N\}\).
Placing the tags on the \(B\)-layer and the roots on the \(A\)-layer, whenever all \(k\)
tags hit \(k\) distinct roots \(Z_{e(1)}, \dots, Z_{e(k)} \in R\), swapping the
outgoing edges at two of those roots right-multiplies the induced permutation
\(\Pi|_e \in S_k\) by the corresponding transposition without altering any first-hit
root. Averaging over all relabelings of \(e\) by conjugacy invariance bounds the
unnormalized transposition discrepancy of \(\mathcal{L}(\Pi|_e)\) by the total weight
of configurations where some tag misses \(R\) or two tags collide at the same root,
which is at most \((k + k^2)(\E_{\mathcal{S}_n}[P_{\mathrm{all}}] + W) / N \le (k + k^2) \eta (4 W + 3 Z)\).
Dividing by \(W\) and passing to the continuous-time limit \(n \to \infty\) (where
\(W \to Z\) and each induced probability converges to its exact heat-trace value)
yields
\[
\bigl\lvert \Pr_g(\Pi|_e = \sigma) - \Pr_g(\Pi|_e = \sigma s) \bigr\rvert
  \le 7 (k + k^2) \eta
\]
for every transposition \(s \in S_k\). Since \(S_k\) is generated by transpositions,
choosing \(\eta\) sufficiently small from \((k, \varepsilon)\) establishes uniform
thresholds \(H_1, R_1, c_1 > 0\) such that \(h \ge H_1\), \(\ell / h \ge R_1\), and
\(\log \ell \le c_1 B\) force \(\dtv(\mathcal{L}_{p_g}(\Pi|_e), U_k) < \varepsilon\)
for every injection \(e\).

\subsection{Bounded aspect ratios}
\label{subsec:narrow}

It remains to cover boxes in \(\mathcal{W}(G, \Theta)\) with bounded aspect ratio
\(\ell / h \le R_1\) (and exact \(T = 0\)). Whenever \(T = 0\),
Proposition~\ref{prop:zero-temp} gives \(p_g^{(0)} = U_N\), and deleting names from a
uniform permutation produces the exact uniform law \(U_k\). For \(T > 0\) and
\(\ell / h \le R_1\), the identities \(h^2 g N = \ell^3\) and \eqref{eq:meso-beta}
immediately yield
\begin{equation}
\label{eq:narrow-params}
\frac{g N}{\ell} = \left(\frac{\ell}{h}\right)^2 \le R_1^2,
\qquad
\ell^2 \le R_1^2 D \beta.
\end{equation}
Under the growing-window finite-box hypotheses with parameter \(E \ge 4096\), the
quantitative fixed-subset estimate yields \(\dtv(\mathcal{L}_{p_g}(\Pi|_e), U_k) \le c_k / E\)
for a constant \(c_k > 0\) depending only on \(k\). Thus a box with bounded aspect ratio
automatically lies in this diffusive parameter regime with fixed constant
\(E = \max(4096, D, R_1^2, R_1^2 D, c_k / \varepsilon + 1)\).
Set \(M = \lceil \exp(\exp(E^{38})) \rceil\).
\begin{itemize}
\item If \(N \ge M\), the quantitative fixed-subset bound of the growing diffusive
window applies directly with constant \(E\) and yields
\(\dtv(\mathcal{L}_{p_g}(\Pi|_e), U_k) < \varepsilon\).
\item If \(N \le M\), then the \(\ell\)-uniform cooling bound of
Section~\ref{subsec:zero-temp} provides an integer \(j = j(D, M, k, \varepsilon)\) such
that \(\beta > j \ell^2\) ensures \(\dtv(\mathcal{L}_{p_g}(\Pi|_e), U_k) < \varepsilon\)
regardless of \(\ell\). Because \(h^2 g N = \ell^3\) and \(g \le D\), taking
\(h \ge 1 + (j D)(j D^2 M)^2\) forces \(j D \ell^2 < h^2 \le D \beta\) and hence
\(\beta > j \ell^2\), even if both \(\ell\) and \(N\) remain bounded.
\end{itemize}
Taking \(H = \max(1, H_1, 1 + (j D)(j D^2 M)^2)\) and \(c = c_1\) unites the large-box,
bounded-aspect-ratio, and zero-temperature branches into a single uniform finite-box
statement, proving Theorem~\ref{thm:mesoscopic}(1) and the fixed-subset part of
Theorem~\ref{thm:mesoscopic}(2). Note that if \(k > N\), no injection
\(\{1,\dots,k\} \hookrightarrow \{1,\dots,N\}\) exists and the universal assertion holds
vacuously; for \(k = 0\), \(S_0\) is trivial and \(\dtv = 0\).

\section{From Fixed-Subset Uniformity to \texorpdfstring{\(\PD(1)\)}{PD(1)}}
\label{sec:empirical}

In the mesoscopic dilute window below diffusion time, Theorem~\ref{thm:mesoscopic}
controls only the induced permutation \(\Pi|_e\) on fixed finite subsets of names, not
the full-group law \(p_g\) or the short-cycle counts \(C_j\). Remarkably, uniform
fixed-\(k\) deletion to \(U_k\) alone is already strong enough to determine both the
pair probability \(P_2 \to 1/2\) and, whenever \(N \to \infty\), weak convergence of
the full decreasing cycle partition \(p^\downarrow\) to \(\PD(1)\) in the \(\ell^1\)
norm topology, with no short-cycle limit required.

\subsection{Exact cycle-share variance}
\label{subsec:variance}

Fix \(N \ge 1\), \(1 \le k \le N\), and an injection
\(e : \{1,\dots,k\} \hookrightarrow \{1,\dots,N\}\). For a permutation \(\pi \in S_N\),
let \(v\) range over the cycles (orbits) of \(\pi\), and let
\[
p_v(\pi) = \frac{\abs{v}}{N},
\qquad
q_v(\pi) = \frac{\abs{v \cap \mathrm{range}(e)}}{k}
\]
denote the true and empirical mass fractions of cycle \(v\) (with \(q_v = 0\) for
cycles missed by \(\mathrm{range}(e)\)). Because first-return deletion preserves the
same-cycle equivalence relation on \(\mathrm{range}(e)\), the nonzero values of \(q_v\)
coincide precisely with the normalized cycle lengths of the induced permutation
\(\pi|_e \in S_k\).

\begin{lemma}[Exact empirical cycle-share variance]
\label{lem:variance}
Let \(p \in \mathcal{P}(S_N)\) be any conjugacy-invariant probability law on \(S_N\)
with \(N \ge 1\), and let \(r \in [0, 1]\) be the common same-cycle probability
\(P_2(p; i, j) = r\) for all distinct \(i \neq j\) (taking \(r = 0\) if \(N = 1\)).
Then for every \(1 \le k \le N\) and every injection
\(e : \{1,\dots,k\} \hookrightarrow \{1,\dots,N\}\),
\begin{equation}
\label{eq:variance-exact}
\E_p\left[\sum_{v} \bigl(q_v(\pi) - p_v(\pi)\bigr)^2\right]
  = (1 - r)\left(\frac{1}{k} - \frac{1}{N}\right)
  \le \frac{1}{k}.
\end{equation}
\end{lemma}

\begin{proof}
By conjugacy invariance, \(\Pr_p(\pi\text{ joins }i\text{ and }j) = r + (1 - r)\ind_{i = j}\)
for all \(i, j \in \{1,\dots,N\}\). For any two injections \(e : \{1,\dots,k\} \hookrightarrow \{1,\dots,N\}\) and
\(f : \{1,\dots,m\} \hookrightarrow \{1,\dots,N\}\) with \(1 \le k, m \le N\),
expanding the inner product of empirical shares gives
\[
\E_p\left[\sum_{v} q_v^{(e)} q_v^{(f)}\right]
  = \frac{1}{k m} \sum_{i=1}^k \sum_{j=1}^m \Pr_p\bigl(\pi\text{ joins }e(i)\text{ and }f(j)\bigr)
  = r + (1 - r)\,\frac{\abs{\mathrm{range}(e) \cap \mathrm{range}(f)}}{k m}.
\]
Setting \((e, f) = (e, e)\), \((e, \mathrm{id}_N)\), and
\((\mathrm{id}_N, \mathrm{id}_N)\) gives the three quadratic terms
\(r + (1 - r)/k\), \(r + (1 - r)/N\), and \(r + (1 - r)/N\). Subtracting twice the
cross term from the sum of the two squares yields \eqref{eq:variance-exact}.
\end{proof}

\subsection{Rearrangement bound for \texorpdfstring{\(\PD(1)\)}{PD(1)}}
\label{subsec:rearrangement}

Controlling the mean squared error \(\sum_v (q_v - p_v)^2\) alone does not bound the
\(\ell^1\) distance \(\norm{q^\downarrow - p^\downarrow}_1\), because many tiny cycles
could carry macroscopic total mass. To control both unseen small cycles and large
cycles simultaneously, fix a threshold \(\delta \in (0, 1]\) and let
\(D_\delta(\pi|_e)\) be the empirical fraction of sampled names lying in cycles of
\(\pi|_e\) of length at most \(\lfloor \delta k \rfloor\).

\begin{lemma}[Empirical \(\ell^1\) approximation]
\label{lem:sample-distance}
For every \(\pi \in S_N\) (\(1 \le k \le N\)), every injection
\(e : \{1,\dots,k\} \hookrightarrow \{1,\dots,N\}\), and every \(\delta \in (0, 1]\),
\begin{equation}
\label{eq:sample-distance}
\norm{p^\downarrow(\pi) - p^\downarrow(\pi|_e)}_1
  \le 2\left(D_\delta(\pi|_e) + \delta + \delta^{-2} \sum_v (q_v(\pi) - p_v(\pi))^2\right).
\end{equation}
Consequently, for every central law \(p \in \mathcal{P}(S_N)\),
\begin{equation}
\label{eq:mean-distance}
\E_p\bigl[\norm{p^\downarrow(\pi) - p^\downarrow(\pi|_e)}_1\bigr]
  \le 2\left(2\delta + 2\,\dtv\bigl(\mathcal{L}_p(\Pi|_e), U_k\bigr) + \frac{1}{\delta^2 k}\right).
\end{equation}
\end{lemma}

\begin{proof}
For any \(x, y \ge 0\) and \(\delta > 0\), one checks by cases (\(x \le \delta\),
\(x - y \le \delta x\), and \(x > \delta, x - y > \delta x \implies x - y > \delta^2\))
that
\[
\abs{x - y} \le 2\bigl(\ind_{x \le \delta}\, x + \delta x + \delta^{-2}(x - y)^2\bigr) + (y - x).
\]
Since decreasing rearrangement is a contraction in \(\ell^1\), summing this pointwise
inequality over all cycles \(v\) of \(\pi\) with \(x = q_v\) and \(y = p_v\) (using
\(\sum_v p_v = \sum_v q_v = 1\) and noting that \(q_v \le \delta\) implies
\(\abs{v \cap \mathrm{range}(e)} \le \lfloor \delta k \rfloor\)) gives
\eqref{eq:sample-distance}. Under the uniform permutation \(U_k\), the cycle length of
a fixed element is uniform on \(\{1,\dots,k\}\), so
\(\E_{U_k}[D_\delta] = \lfloor \delta k \rfloor / k \le \delta\). Since
\(0 \le D_\delta \le 1\), replacing \(U_k\) by \(\mathcal{L}_p(\Pi|_e)\) adds at most
\(2\,\dtv(\mathcal{L}_p(\Pi|_e), U_k)\). Combining with Lemma~\ref{lem:variance} gives
\eqref{eq:mean-distance}.
\end{proof}

We can now complete the proofs of Theorem~\ref{thm:diffusive-tv}(2) and
Theorem~\ref{thm:mesoscopic}(2)--(3). For the pair probability, take \(k = 2\) and any
distinct \(i, j \in \{1,\dots,N\}\) with embedding \(e(1) = i\), \(e(2) = j\). Because
\(i\) and \(j\) lie in the same cycle of \(\pi\) if and only if \(\pi|_e\) is the
transposition \((1\thinspace 2) \in S_2\), we have
\[
\abs{P_2(p; i, j) - \tfrac{1}{2}} \le 2\,\dtv\bigl(\mathcal{L}_p(\Pi|_e), U_2\bigr).
\]
Thus Theorem~\ref{thm:mesoscopic}(1) with \(k = 2\) and \(\varepsilon = 1/8\) gives the
finite-box bound \(P_2 \ge 1/4\), while asymptotic fixed-subset uniformity gives
\(P_2 \to 1/2\) uniformly across all distinct pairs in both the diffusive regime (even
with oscillating \(\beta_n / \ell_n^2\)) and the mesoscopic regime (even with bounded
\(N_n\)).

For the macroscopic \(\PD(1)\) limit, let \(f : \ell^1(\Nat) \to [0,1]\) be any
\(C\)-Lipschitz function. By \eqref{eq:mean-distance}, for any \(1 \le k \le N\) and
\(\delta \in (0, 1]\),
\begin{align*}
\bigl\lvert \E_p\bigl[f(p^\downarrow)\bigr] - \E_{\PD(1)}[f] \bigr\rvert
  &\le C\,\E_p\bigl[\norm{p^\downarrow(\pi) - p^\downarrow(\pi|_e)}_1\bigr]
       + 2\,\dtv\bigl(\mathcal{L}_p(\Pi|_e), U_k\bigr) \\
  &\qquad + \bigl\lvert E_k[f(p^\downarrow)] - \E_{\PD(1)}[f] \bigr\rvert \\
  &\le 2 C \left(2\delta + \frac{1}{\delta^2 k}\right)
       + (4 C + 2)\,\dtv\bigl(\mathcal{L}_p(\Pi|_e), U_k\bigr) \\
  &\qquad + \bigl\lvert E_k[f(p^\downarrow)] - \E_{\PD(1)}[f] \bigr\rvert.
\end{align*}
Given \(\varepsilon > 0\), choose first \(\delta \in (0, 1]\) so that
\(4 C \delta < \varepsilon / 3\). Since \(E_k[f(p^\downarrow)] \to \E_{\PD(1)}[f]\) as
\(k \to \infty\) by the uniform-permutation limit of Section~\ref{subsec:joint-zero},
we may next fix \(k \ge 1\) large enough that both \(2 C / (\delta^2 k) < \varepsilon / 6\)
and \(\abs{E_k[f(p^\downarrow)] - \E_{\PD(1)}[f]} < \varepsilon / 6\). Finally, advance
\(n\) so that \(N_n \ge k\) (using \(N_n \to \infty\)) and
\((4 C + 2)\,\dtv(\mathcal{L}_{p_n}(\Pi|_e), U_k) < \varepsilon / 3\). Since bounded
Lipschitz functions in \([0,1]\) determine weak convergence of probability measures on
the metric space \(\ell^1(\Nat)\) (Portmanteau theorem), this proves
\eqref{eq:diffusive-pd} and \eqref{eq:k11-pd} for every bounded continuous function on
\(\ell^1(\Nat)\).

\section{Discussion}
\label{sec:discussion}

We have determined the named canonical permutation law \(p_g \in \mathcal{P}(S_N)\) of
the dilute three-dimensional soft-core Bose--Hubbard gas in two complementary regimes.
At and beyond box diffusion time, total variation convergence to the ideal gas on all
\(N\) labels captures the full microscopic structure of the exchange-cycle ensemble,
including the sharp finite-\(b\) separation \(0 < D_b < 1\) from uniform permutations
produced by non-zero momentum modes on short cycles, alongside asymptotic independence
of short counts and \(\PD(1)\) macroscopic fractions. Below diffusion time, across the
entire healing-length window \(0 < g \le G\), \(0 < \rho \le 2\),
\(h = (g\rho)^{-1/2} \to \infty\), \(\log \ell = o(\rho h^3)\), and
\(0 \le T \le \Theta g\rho\), an auxiliary random selection of worldline segments
grouped by starting position on the healing-length scale and a determinantal hitting
bound driven by three-dimensional effective resistance still force uniform fixed-\(k\)
deletion to \(U_k\) (and hence \(P_2 \to 1/2\)) and, whenever \(N \to \infty\),
macroscopic \(\PD(1)\) cycle fractions in \(\ell^1\).

From the perspective of ultracold bosonic atoms in three-dimensional optical lattices
\cite{Jaksch1998,Greiner2002} and worldline quantum Monte Carlo
\cite{PollockCeperley1987,Ceperley1995,ProkofevSvistunovTupitsyn1998}, these results
establish \(\PD(1)\) cycle-length statistics directly for a microscopic interacting
lattice Bose gas in the dilute regimes considered here, complementing numerical studies
of spatial lattice permutations~\cite{GrosskinskyLovisoloUeltschi2012} and exchange
cycles in two-dimensional hardcore Bose--Hubbard
models~\cite{ShpaniLinguaWangCapogrossoSansone2020}. At the same time, they highlight a
subtle finite-size distinction: along diffusive sequences with any finite limiting ratio
\(\beta / \ell^2 \to b \in (0, \infty)\), macroscopic cycle fractions converge to
\(\PD(1)\), yet short cycles (even fixed points alone) carry a strictly positive excess
intensity \(\nu_j(b) - 1/j > 0\) that prevents the full permutation law from
approaching \(U_N\) in total variation. On the probabilistic side,
the two-stage combination of alternating inclusion--exclusion selection and averaged-row
determinantal hitting estimates avoids both cycle factorization and global split-merge
Markov assumptions, suggesting broader applicability to interacting spatial random
permutations and random loop models~\cite{BetzUeltschi2011,QuitmannTaggi2023}.

Several natural questions remain open outside the scope of the present theorems:
\begin{enumerate}
\item \emph{Full-group total variation below diffusion time.} Does \(\dtv(p_g, p_0)\)
continue to vanish throughout the mesoscopic window \(\beta/\ell^2 \to 0\), or do
repulsive interactions deform the short-cycle Poisson intensities once \(g N / \ell\)
diverges?
\item \emph{Fixed-parameter thermodynamic limit.} Establishing \(\PD(1)\) cycle
statistics (or determining the relationship between the macroscopic cycle mass fraction
and the condensate fraction, which can differ in infinite-range hard-core
models~\cite{BolandPule2008}) at fixed positive density \(\rho > 0\), fixed repulsion
\(g > 0\), and fixed positive temperature \(0 < T < T_c(g, \rho)\) as
\(\ell \to \infty\) remains an outstanding open problem for interacting lattice bosons.
\item \emph{Joint path-and-permutation convergence.} Theorem~\ref{thm:diffusive-tv}
controls the permutation marginal \(p_g \in \mathcal{P}(S_N)\) in total variation,
rather than the full joint position-and-trajectory Gibbs measure; clarifying how
repulsive short-range correlations modify the spatial embedding of macroscopic cycles
at fixed \(g > 0\) is an interesting direction for further work.
\end{enumerate}

\appendix
\section{Formal Verification in Lean~4}
\label{app:verification}

Every theorem, proposition, and lemma in Sections~\ref{sec:intro}--\ref{sec:empirical}
is formally proved in Lean~4.36.0~\cite{Lean4} using Mathlib~v4.36.0~\cite{Mathlib} in
the standalone companion repository
\code{dilute-bh-permutation-lean} (392 files, 2,020,642 bytes, 369 Lean \code{module}
files totaling 44,646 physical lines, commit \code{b6444a8}, Apache-2.0 license;
publicly available at \url{https://github.com/takkyu2/dilute-bh-permutation-lean} and
archived on Zenodo at
\href{https://doi.org/10.5281/zenodo.25696055}{doi:10.5281/zenodo.25696055}). The
formalization builds on thirteen foundational Bose--Hubbard modules in \code{BH/}
reused or adapted from the companion library \code{cubic-bose-hubbard-bec-lean}
(Zenodo \href{https://doi.org/10.5281/zenodo.25576090}{doi:10.5281/zenodo.25576090}),
together with 352 new modules in \code{Gas/}, \code{Challenge.lean}, and
\code{Solution.lean}.

\subsection{Formalization overview}
\label{app:spec}

The independent specification \code{Challenge.lean} (290 physical lines, 13,918 bytes)
imports only \code{Mathlib} and declares all 65 named model definitions together with
22 public theorem slots in the \code{Dilute} namespace. The proof entry point
\code{Solution.lean} proves all 22 targets from the 365 imported \code{BH/} and
\code{Gas/} modules without ever importing \code{Challenge.lean}. Outside the 22
statement slots in \code{Challenge.lean}, there are zero \code{sorry} placeholders,
zero custom axioms, and zero \code{native_decide} or metaprogramming bypass tokens
anywhere in the repository.

Every public theorem and its entire transitive dependency closure depend solely on
Lean's three standard axioms (\code{propext}, \code{Classical.choice},
\code{Quot.sound}). Table~\ref{tab:theorems} records the correspondence between the
principal results in this paper and the 22 verified comparison targets in
\code{Challenge.lean} and \code{Solution.lean} (note that Theorem~\ref{thm:mesoscopic}
corresponds to five public targets, while intermediate propositions and lemmas in
Sections~\ref{sec:diffusive}--\ref{sec:empirical} are proved as internal declarations
within the verified modules), while Table~\ref{tab:modules} maps each mathematical
stage to its Lean model declarations and module groups.

\begin{table}[t]
\centering
\scriptsize
\caption{Correspondence between the principal results in this paper and the 22 verified
comparison targets in \code{Challenge.lean} and \code{Solution.lean} (namespace \code{Dilute}).}
\label{tab:theorems}
\begin{tabularx}{\textwidth}{@{}l l >{\raggedright\arraybackslash}X@{}}
\toprule
Paper reference & Lean target (\code{Dilute.*}) & Core proof module and role \\
\midrule
Prop.~\ref{prop:micro}(1) & \code{canonical_trace} & \code{Gas.Boson} (\code{trace_identity}); symmetric-sector trace \\
Prop.~\ref{prop:micro}(2) & \code{named_probability} & \code{Gas.Canonical} (\code{norm_pos}); positivity and centrality \\
Prop.~\ref{prop:micro}(3) & \code{deleting_names} & \code{Gas.Deletion} (\code{unique_induced}); first-return uniqueness \\
Prop.~\ref{prop:ideal-cycles} & \code{ideal_cycles} & \code{Gas.FreeCycles} (\code{free_factor}); ideal cycle product \\
Prop.~\ref{prop:zero-temp} & \code{zero_temperature} & \code{Gas.Temperature} (\code{at_zero}); fixed-box \(T = 0\) limit \\
Prop.~\ref{prop:two-names} & \code{two_names} & \code{Gas.Pair} (\code{pair_lower}); finite-box pair lower bound \\
\S\ref{subsec:results} (witness) & \code{diffusion_examples} & \code{Gas.WindowData} (\code{nontrivial_examples}); diffusive witness \\
Thm.~\ref{thm:diffusive-tv}(1) & \code{B13} & \code{Gas.B13} (\code{full_tv}); full \(S_N\) TV to ideal gas \\
Thm.~\ref{thm:diffusive-tv}(2) & \code{diffusion_cycles} & \code{Gas.RegularCycles} (\code{Diffusive.cycles}); oscillating-ratio \(P_2,\PD(1)\) \\
\S\ref{subsec:results}, \S\ref{subsec:joint-zero} & \code{stick_partition} & \code{Gas.PDsupport} (\code{pd_normalized}); GEM(1) / \(\PD(1)\) on \(\ell^1\) \\
Thm.~\ref{thm:joint-gap}(1) & \code{short_long} & \code{Gas.PDsupport} (\code{Dilution.F1}); joint \(Q_{b,k} \otimes \PD(1)\) \\
Thm.~\ref{thm:joint-gap}(2) & \code{distance_from_uniform} & \code{Gas.UniformGap} (\code{uniform_distance}); limiting gap \(D_b\) \\
Thm.~\ref{thm:joint-gap}(3) & \code{finite_gap} & \code{Gas.PoissonOverlap} (\code{overlap_bound}); \(0 < D_b \le 1 - \ee^{-s_b} < 1\) \\
Thm.~\ref{thm:thermal-diffusion} & \code{thermal_diffusion} & \code{Gas.ThermalLimit} (\code{absolute_results}); \(T \ge 0\) diffusive limits \\
\S\ref{subsec:results} (aux.) & \code{induced_uniform} & \code{Gas.TagWindow} (\code{Diffusive.tags}), \code{Gas.Growing} (\code{Growing.tags}); fixed tags in \code{Diffusive}/\code{Growing} \\
\S\ref{subsec:results} (witness) & \code{below_diffusion} & \code{Gas.TagWindow} (\code{fast_growing}); subdiffusive \code{Growing} witness \\
Thm.~\ref{thm:mesoscopic}(1) & \code{K12} & \code{Gas.K10} (\code{finite_window}); uniform finite-box fixed-tag bound \\
Thm.~\ref{thm:mesoscopic}(1) & \code{K12_pair} & \code{Gas.RegularCycles} (\code{window_quarter}); finite-box \(P_2 \ge 1/4\) \\
Thm.~\ref{thm:mesoscopic}(2) & \code{K10} & \code{Gas.K10} (\code{Mesoscopic.tags}); asymptotic fixed-tag uniformity \\
Thm.~\ref{thm:mesoscopic}(2) & \code{K11_pair} & \code{Gas.SamplePair} (\code{Mesoscopic.pair}); uniform \(P_2 \to 1/2\) \\
Thm.~\ref{thm:mesoscopic}(3) & \code{K11_ranked} & \code{Gas.K11} (\code{Mesoscopic.PD}); mesoscopic \(p^\downarrow \Rightarrow \PD(1)\) \\
\S\ref{subsec:results}, \eqref{eq:power-example} & \code{power_example} & \code{Gas.PowerBox} (\code{power_result}); power-law subdiffusive witness \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[t]
\centering
\scriptsize
\caption{Mapping of paper sections to Lean model definitions (all 65 named declarations
audited by \code{scripts/Interface.lean}) and proof module groups.}
\label{tab:modules}
\begin{tabularx}{\textwidth}{@{}l >{\raggedright\arraybackslash}p{0.34\textwidth} >{\raggedright\arraybackslash}X@{}}
\toprule
Section & Key Lean definitions (\code{Dilute.*}) & Main proof modules (\code{BH/*}, \code{Gas/*}) \\
\midrule
\S\ref{sec:microscopic} & \code{Site}, \code{Config}, \code{Perm}, \code{side}, \code{contact}, \code{bonds}, \code{H}, \code{mass}, \code{totalMass}, \code{law}, \code{order}, \code{equally}, \code{tv}, \code{pairProb}, \code{sameProb}, \code{swapCost}, \code{symBasis}, \code{lawAt}, \code{Arc}, \code{Induces}, \code{deletedLaw} & \code{BH.Model}, \code{BH.Equilibrium}, \code{BH.TwoTime}, \code{BH.Sectors}, \code{BH.PathTrace}, \code{Gas.Model}, \code{Gas.Fourier}, \code{Gas.Canonical}, \code{Gas.Boson}, \code{Gas.FreeCycles}, \code{Gas.Deletion}, \code{Gas.ZeroTemp}, \code{Gas.Temperature}, \code{Gas.Limit}, \code{Gas.Pair} \\
\S\ref{sec:diffusive} & \code{Run}, \code{Run.distribution}, \code{Run.ratio}, \code{Diffusive}, \code{AsRatio} & \code{BH.KineticControl}, \code{Gas.Orbit}, \code{Gas.Projector}, \code{Gas.Tangent}, \code{Gas.OneMode}, \code{Gas.Reconstruct}, \code{Gas.ModeTail}, \code{Gas.Closed}, \code{Gas.Swing}, \code{Gas.Cold}, \code{Gas.ColdLimit}, \code{Gas.UniformShort} \\
\S\ref{sec:lifting} & \code{Shape}, \code{Counts}, \code{profile}, \code{lengthOf}, \code{counts}, \code{theta}, \code{modeLimit}, \code{intensityAt}, \code{means}, \code{powers}, \code{poisson}, \code{jointPoisson}, \code{countGap}, \code{productGap}, \code{extraMean}, \code{Pieces}, \code{Masses}, \code{Observation}, \code{ranked}, \code{pack}, \code{sortMass}, \code{lengths}, \code{fractions}, \code{recorded}, \code{Draws}, \code{uniforms}, \code{laterDraws}, \code{sticks}, \code{gem}, \code{pd}, \code{PDmean}, \code{DiffusiveAt} & \code{Gas.Panel}, \code{Gas.Clip}, \code{Gas.Omit}, \code{Gas.Aligned}, \code{Gas.Quadratic}, \code{Gas.Regular}, \code{Gas.Smoothing}, \code{Gas.Weights}, \code{Gas.Debt}, \code{Gas.Target}, \code{Gas.Lift}, \code{Gas.Factorial}, \code{Gas.Inversion}, \code{Gas.CountLimit}, \code{Gas.B13}, \code{Gas.PD}, \code{Gas.UniformPD}, \code{Gas.UniformJoint}, \code{Gas.FiniteChange}, \code{Gas.F1}, \code{Gas.PDsupport}, \code{Gas.ProductGap}, \code{Gas.UniformGap}, \code{Gas.PoissonOverlap}, \code{Gas.ThermalRun}, \code{Gas.ThermalLimit} \\
\S\ref{sec:mesoscopic} & \code{InWindow}, \code{Mesoscopic} & \code{BH.Packets}, \code{BH.SmallBox}, \code{BH.Stopping}, \code{Gas.BulkInsert}, \code{Gas.BulkDensity}, \code{Gas.BulkLower}, \code{Gas.SoftTail}, \code{Gas.WingBound}, \code{Gas.Useful}, \code{Gas.Cells}, \code{Gas.Select}, \code{Gas.ZTelescope}, \code{Gas.MarkLaw}, \code{Gas.Thick}, \code{Gas.CommonFace}, \code{Gas.Sew} \\
\S\ref{sec:routing} & \code{Tagged}, \code{Growing}, \code{fastBox}, \code{fastRun}, \code{powerRun} & \code{Gas.DetRows}, \code{Gas.DetAverage}, \code{Gas.DetLaw}, \code{Gas.DetResistance}, \code{Gas.DetTail}, \code{Gas.CubicResistance}, \code{Gas.ChannelBound}, \code{Gas.ExcursionSplit}, \code{Gas.PeakBound}, \code{Gas.PaintCapacity}, \code{Gas.ReadMarks}, \code{Gas.RootLaw}, \code{Gas.RouteMean}, \code{Gas.LongTags}, \code{Gas.UniformScale}, \code{Gas.Growing}, \code{Gas.Narrow}, \code{Gas.K10}, \code{Gas.PowerBox} \\
\S\ref{sec:empirical} & (uses \code{sameProb}, \code{fractions}, \code{PDmean}) & \code{Gas.SampleCycles}, \code{Gas.ShareVariance}, \code{Gas.SampleDust}, \code{Gas.SampleDistance}, \code{Gas.SamplePair}, \code{Gas.K11}, \code{Gas.RegularCycles} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Verification record}
\label{app:replay}

On December~26, 2026 (UTC), a single-pass clean source build and full audit was
executed on an Ubuntu~24.04.5~LTS x86-64 Linux host (\code{leanprover/lean4:v4.36.0},
commit \code{611c117b}, Mathlib \code{v4.36.0}, commit \code{fc4f59e5}, one thread per
Lean worker, four parallel audit workers):
\begin{itemize}
\item Clean build of \code{Challenge} and \code{Solution} across all 367 buildable
modules (longest file \code{BH/Sectors.lean}, 2,747 lines): 914.08~s, exit~0, zero
warnings outside the 22 \code{Challenge.lean} statement slots.
\item Parallel post-build checks (pre-comparator total 933.10~s, single-process peak
RSS 7.78~GiB; sampled process-tree peak 11.92~GiB): \code{Axioms.lean} (1.87~s, all
22 targets on the three standard axioms), independent namespace restatement in
\code{Restated} converting \code{Run} strictly by its four data fields (3.11~s),
\code{scripts/Interface.lean} (11.91~s, auditing all 366 solution modules, 7,247 local
kernel declarations including 5,868 theorems and 1,229 definitions, all 95 non-slot
declarations and 65 named model declarations in \code{Challenge}, and exact type and
dependency equality), and deterministic rational checks in \code{scripts/examples.py}
(1.74~s).
\item Dual-kernel Lake Comparator replay inside \code{bubblewrap} (180.36~s, sampled
process-tree peak 7.53~GiB, exit~0): both \code{con-ron} (\code{v4.37.0-rc2},
\code{--jobs=2 --verified}, accepting 67,941 exported declarations) and Lean's default
kernel independently accepted all 22 targets (\code{Your solution is okay!}).
\end{itemize}

Subsequent standalone packaging edited only comments in 8 Lean files, leaving 100\% of
non-comment Lean tokens byte-for-byte identical (comment-stripped SHA-256
\code{dfe066f35ace31e9...}, final \code{lean-sha256} \code{1dc5877b92c4bde5...},
final \code{inputs-sha256} \code{a700fe84a7842c5d...} across 382 verification inputs).
Offline manifest checks (\code{scripts/check.py} with \code{--manifest}), static
contract checks against \code{PalomarSubmission}, and the standalone rational checks in
\code{scripts/examples.py} all passed on the packaged tree. In particular,
\code{scripts/examples.py} verifies deterministically with exact Python rationals:
all 46,080 permutation/subset pairs at \(N = 6\) (checking uniform deletion under
\(U_6\), and checking Lemma~\ref{lem:variance} individually on each of the 11 conjugacy
classes across all nonempty subsets), the averaged-row determinant identity of
\eqref{eq:missed-law} on \(N = 6\) with the three-color partition \((0,0,1,1,2,2)\)
across non-root sizes \(0, 4, 5, 6\) (including zero and fractional determinants), and
rigorous rational Taylor enclosures of width \(< 10^{-20}\) for \(P_2\) on the \(3^3\)
torus at \(N = 2\) (e.g., \(P_2 \in [0.1160998447408950, 0.1160998447408951]\) at
\(g = 1, \beta = 1/2\)). Separately, at \(g = 0, \beta = 1/2\), the rational Taylor
enclosure \(P_2 \in [0.1268482426177816, 0.1268482426177817]\) overlaps the exact
free-gas Fourier trace formula~\eqref{eq:ideal-cycles}.

\end{document}